\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{computation}[theorem]{Computation}

\DeclareUrlCommand\code{\urlstyle{tt}\Urlmuskip=0mu\relax}

\hypersetup{pdftitle={Linear stability of Hagen--Poiseuille flow at every Reynolds number},pdfauthor={Julius Chandler}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\eps}{\varepsilon}
\newcommand{\grad}{\nabla}
\newcommand{\lap}{\Delta}
\newcommand{\tht}{\vartheta}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\MM}{\mathcal M}
\newcommand{\BB}{\mathcal B}
\newcommand{\calD}{\mathcal D}
\newcommand{\ind}[1]{\mathbf1_{\{#1\}}}
\title[Linear stability of Hagen--Poiseuille flow]{Linear stability of Hagen--Poiseuille flow\protect\\ at every Reynolds number}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{18 December 2026. First posted on Zenodo on 20 December 2026, \href{https://doi.org/10.5281/zenodo.25445398}{doi:10.5281/zenodo.25445398}}
\begin{document}
\begin{abstract}
Steady pressure-driven flow through a straight circular pipe with no slip at the wall is linearly stable at every Reynolds number. For each positive Reynolds number the real parts of the modal eigenvalues have a strictly negative supremum over all real axial wavenumbers and integer angular orders. Every finite-energy solenoidal disturbance with zero normal trace decays exponentially under the analytic semigroup, with constants depending on the Reynolds number. The same estimate holds for every axial period. To exclude neutral waves we bound an integral in the axisymmetric case and otherwise compare solutions from the axis and the wall, using a complex path when the product of the absolute axial wavenumber and Reynolds number is large. Lean checks the deduction of the stability and decay estimates from 22 analytic hypotheses based on textbook results and six mathematical consequences of seven computer-assisted tests.
\end{abstract}
\maketitle

\section{Introduction}
Linear stability of Hagen--Poiseuille flow at every Reynolds number
and all wavenumbers is a classical open problem. Sexl studied normal
modes in a circular pipe in 1927.
By 1969 stability was generally conjectured \cite[p.~209]{davey}.
Computed spectra support it up to $R=10^7$ \cite{meseguer}.
Analytic results cover the energy range \cite{joseph}, axisymmetric
waves \cite{herron91,herron18,song} and, for each fixed axial period,
sufficiently high Reynolds numbers \cite{chen}. These results leave the general
conjecture open. We prove it. The puzzle is that experiments show
turbulence near $R=2000$ \cite{avila} although no linear wave grows
exponentially. This rules out a growing normal mode as the explanation
and directs attention to transient amplification and nonlinear effects
\cite{tref,schmid}.

We use the radius and the centreline speed as units. The Reynolds
number $R$ then agrees with that based on diameter and mean speed.
Write $D=\{x_\perp\in\R^2:|x_\perp|<1\}$, $r=|x_\perp|$,
$V=1-r^2$ and $\nu=1/R$. On $D\times\R$, or on
$D\times(\R/b\Z)$ with $b>0$, consider
\begin{equation}\label{fluid}
 \partial_t u+V\partial_z u-2r u_r e_z+\grad p=\nu\lap u,\qquad
 \grad\cdot u=0,\qquad u|_{r=1}=0 .
\end{equation}
There is no additional pressure forcing. In a periodic pipe the
perturbation pressure is periodic and the axially constant velocity
may have nonzero flux. Denote by $\HH$ the orthogonal
complement in complex $L^2$ of the gradients of $H^1$ potentials.
This is the space of solenoidal velocities with zero normal trace.
With $P$ the orthogonal projection onto $\HH$, the solution means
the mild solution $u(t)=\exp(t\LL_R)u(0)$, where
\[
 \LL_R u=P(\nu\lap u-V\partial_z u+2r u_r e_z),\qquad
 \calD(\LL_R)=\HH\cap H^2\cap H^1_0 .
\]
The wall is the only boundary in these Sobolev conditions.

A mode has cylindrical components and pressure proportional to
$\exp(st+\ii\alpha z+\ii n\tht)$, $\alpha\in\R$, $n\in\Z$.
Put $l=|\alpha|$. In Cartesian coordinates the two circular
polarisations carry orders $n\pm1$.
Write $G_\alpha p=(\grad_D p,\ii\alpha p)$ and
$\lap_\alpha=\lap_D-\alpha^2$, acting on Cartesian components for
vectors. The eigenvalue problem on $D$ is
\begin{equation}\label{mode}
 (s+\ii\alpha V)u-2r u_r e_z+G_\alpha p=\nu\lap_\alpha u,\qquad
 \grad_D\cdot u_\perp+\ii\alpha u_z=0 .
\end{equation}
Here $0\ne u\in H^2\cap H^1_0$, $p\in H^1$, of angular type $n$.
This convention includes regularity at the axis. Equivalently take the
velocity operator $\LL_{R,\alpha,n}$ obtained by projecting onto the
orthogonal complement $\HH_{\alpha,n}$ of $G_\alpha H^1$ in that type.
Denote this projection by $P_{\alpha,n}$. Section~\ref{op} justifies
the maximum in
\[
 m(R,\alpha,n)=\max\{\re s:s\text{ is an eigenvalue in \eqref{mode}}\},
 \qquad M(R)=\sup_{\alpha\in\R,\,n\in\Z}m(R,\alpha,n).
\]

\begin{theorem}\label{main}
For every $R>0$, $M(R)<0$. There is a finite $C(R)\ge1$ such that,
for every $u(0)\in\HH$, the unique mild solution of \eqref{fluid} satisfies
\[
 \norm{u(t)}_2\le C(R)\exp\bigl(M(R)t/2\bigr)\norm{u(0)}_2\qquad(t\ge0).
\]
One constant works on the infinite pipe and for all periods $b>0$.
\end{theorem}

This linear estimate allows transient growth, since $C(R)$ can be
large. It gives no criterion for nonlinear transition under finite-amplitude
disturbances. We give no numerical prefactor or explicit
decay rate. The rate cannot be uniform in $R$, as the axial heat
mode below shows.

\subsection*{Earlier results}
The energy method tests the sign of the instantaneous rate of change
of kinetic energy. Joseph and Carmi \cite{joseph} found a spiral
disturbance giving a limiting value near $81.49$ in this test.
We use the energy method only up to $81$. Spectral calculations
indicate stability far beyond this range. Salwen, Cotton and Grosch
\cite{salwen} obtained agreement between matrix and integration methods
after correcting the calculation for the first angular order.
Meseguer and Trefethen \cite{meseguer} computed linearised pipe flow
up to $R=10^7$. {\AA}s\'en and Kreiss \cite{asen} bounded the pipe
resolvent on parts of the unstable half-plane and the Fourier-transformed
resolvent for selected wavenumbers and Reynolds numbers.
For zero axial frequency see also the
modal and nonmodal analysis of Mach\'a\v cek \cite{mach}.

Chen and Song \cite{song} cite both Herron papers
\cite{herron91,herron18} for axisymmetric stability. The later
abstract states the claim for every Reynolds number and axial
wavenumber. We give a self-contained proof for these disturbances.
Lam \cite{lam} claims stability for all modes. After (3.12) he infers
independence of boundary columns and rows from independence of
solutions. Restriction to the wall can have a kernel.

Chen, Wei and Zhang \cite[Theorem 1.1]{chen} consider the same no-slip
profile $1-r^2$ in a pipe of period $L_z$. For $0<\nu(L_z+1)\le c_0$
they obtain a spectral bound $-c\nu$, with $c>0$ independent of $\nu$
and $c_0>0$ independent of $\nu,L_z$. For nonzero axial modes they
obtain $m_1\le-c\sqrt{\nu/L_z}$. The hypothesis leaves out arbitrarily
long waves at fixed viscosity. We use their radial unknowns. For each
fixed viscosity we allow every real axial frequency, including zero,
and every integer angular order.

For plane Poiseuille flow, Watanabe, Plum and Nakao \cite{watanabe09}
certified instability. Watanabe, Nagatou, Plum and Nakao
\cite{watanabe11} certified stability at $R=2500$, $a=1.019$ in their
notation. Walters and Bassom \cite{walters} enclosed the critical
Reynolds number and certified spectral stability below it for the
linear normal-mode problem. In the pipe the non-axisymmetric equations
remain coupled and the range to be checked is unbounded.

\subsection*{Method}
At fixed nonzero axial frequency and fixed angular order increase $R$
from a sufficiently small positive value. A first loss of stability
would give a wave travelling at real speed with unchanged
amplitude. For axisymmetric waves a wall condition would then make a
weighted integral vanish. The part near the wall is too large for
this to happen. For the other waves the relevant parameter is the
product of the absolute axial wavenumber and the Reynolds number.
On a bounded range of this product we can continue solutions from
both ends and compare them directly.

For large products direct continuation becomes ill-conditioned. We
move the path into the complex plane and stop the two continuations
short of one another. Along the intervening path a quadratic form
increases on every nonzero solution. It starts positive on solutions
coming from the axis and ends negative on solutions coming from the
wall.

The proof is computer-assisted. We use exact rational inequalities and
interval enclosures, assuming IEEE binary64 arithmetic with rounding
to nearest, gradual underflow, no fast-math transformations and no
contraction of operations. The checks reject non-finite operands
before taking extrema, comparing bounds or excluding boxes. The energy and tiling checks also use
outward-rounded \code{mpmath.iv} arithmetic at 128 bits and 30
decimal places respectively. Section~\ref{arithmetic} gives the error
allowances. The programs, inputs and verification records accompany
the paper. Program and log paths are relative to \code{certificates/notes/}
unless specified. For all seven tests the records are the full runs
with these checks, listed in \code{REPLAY.md}. Samples and historical
logs play no part. The reductions to finite domains, series and graph error
bounds, coefficient substitutions and matching at the join are analytic
parts of the proof.

We use bounded-domain Stokes regularity, a right inverse of divergence,
scalar elliptic regularity and trace lifting, the spectral and min--max
theorems, Fredholm theory, Riesz projections and the perturbation and
growth-bound theorems for analytic semigroups.
Sections~\ref{reduction}--\ref{decay} prove Theorem~\ref{main} using
seven finite tests. Sections~\ref{energyproof}--\ref{wall} give the
remaining verification details. Section~\ref{formal} describes the
Lean proof of Theorem~\ref{main} from 22 analytic hypotheses based on textbook
results and six mathematical consequences of the seven tests.

\section{From a growing disturbance to a neutral wave}\label{reduction}
\subsection{The modal operators}
\label{op}
We may take $n\ge0$ and $\alpha=l$. Reflection in a
meridional plane changes $n$ to $-n$ and reverses $u_\tht$.
Complex conjugation reverses both frequencies and conjugates $s$.
Inner products are linear in the first variable. We suppress the angular
factor $2\pi$, using $r\dd r$ for radial norms. Put $L=l^2$, and let
$j_n$ be the first positive zero of the Bessel function $J_n$.

The range of $G_l$ is closed by Poincar\'e modulo constants
for $l=0$ and by the term $l\norm p$ otherwise. For fixed angular
type use the map
\begin{align}\label{block}
 (u,p)\longmapsto\big(& (s+\ii lV-\nu\lap_l)u-2r u_r e_z+G_l p,
             \grad_D\cdot u_\perp+\ii l u_z\big)
\end{align}
from $(H^2\cap H^1_0)^3\times H^1$ to $(L^2)^3\times H^1$ on $D$.
Both spaces are fixed as $l$ varies. The principal map with first
component $-\nu\lap_D u+(\grad_D p,0)$ and second component
$\grad_D\cdot u_\perp$ is Fredholm of index zero. We detail the
regularity input here since we use it again on smooth subdomains of
the pipe.

On a smooth bounded domain in two or three dimensions, the Dirichlet
Stokes problem with zero velocity trace, forcing in $L^2$ and
divergence $g\in H^1$ of integral zero has a unique solution in
$H^2\times(H^1/\C)$ bounded by the data. For $g=0$ use
\cite[Theorem 5.2(1), (5.14), p.~54]{girault} with exponent two.
For general $g$ solve $\lap\phi=g$, $\partial_n\phi=0$ with mean
zero. Neumann regularity bounds $\phi$ in $H^3$ by $\norm g_{H^1}$.
In three dimensions lift the traces
$\Psi=0$, $\partial_n\Psi=-n\times\grad\phi$ to $H^3$ by the Sobolev
trace theorem, with $n$ here the outward normal. Then
$\operatorname{curl}\Psi=n\times\partial_n\Psi=\grad\phi$ at the
boundary. Thus $v=\grad\phi-\operatorname{curl}\Psi$ has zero trace,
divergence $g$ and the required $H^2$ bound. In two dimensions replace
the curl by $J\grad\Psi$ with $J$ rotation by $\pi/2$ and lift
$\Psi=0$, $\partial_n\Psi=\grad\phi\cdot Jn$. Subtract $v$ and use
the solenoidal result.

Apply this inverse on the disc and the scalar Dirichlet inverse on
the axial component. Both commute with rotations. For the principal
map the constant pressure kernel and the mean divergence cokernel
occur exactly at $n=0$, even for $l>0$. The lower order terms of
\eqref{block}, including $\ii l u_z$ into $H^1$, are compact by
Rellich's theorem, preserving the index. In the full block a
pressure-only kernel is impossible unless $(l,n)=(0,0)$.
For $(l,n)\ne(0,0)$ the map is therefore invertible off the spectrum,
with inverse continuous
in $(s,l,\nu)$ in operator norm. Its velocity component on data $(f,0)$
gives the modal resolvent for $f\in\HH_{l,n}$. Eigenfields are smooth
in the interior by elliptic bootstrapping with divergence $-\ii l u_z$
in the transverse problem (or first use $\lap_l p=4\ii l r u_r$).
Away from the axis the divergence equation gives $u_r'$ and its
derivative gives $u_r''$ in terms of first derivatives. Radial
momentum then gives $p'$, and the other two equations give
$u_\tht'',u_z''$. This regular system gives smoothness up to the wall.

For $(l,n)=(0,0)$, incompressibility and integrability give $u_r=0$.
The azimuthal and axial components diffuse independently, with top
eigenvalue $-\nu j_0^2$ from the axial component. At $l=0$, $n>0$,
the transverse Stokes equation is independent of $u_z$ and strictly
dissipative. If the transverse velocity vanishes, the axial equation
is the heat equation. Thus every zero-frequency mode is stable.

Write $A_{l,n}$ for the projected $\lap_l$ with the stated velocity
domain. It is negative self-adjoint with compact resolvent. Indeed,
the same block argument with the flow terms deleted (the heat blocks at
$(0,0)$) gives a surjective
positive shift of the symmetric operator, with inverse bounded into
$H^2$ and hence compact. The inverse is symmetric and injective, so has
dense range. The other terms are bounded on each fixed mode.
In particular the full modal operator has compact resolvent.

Every mode has eigenvalues. The space is infinite
dimensional, as is seen by taking planar curls of smooth scalar functions
supported in disjoint annuli. By min--max, the number of eigenvalues of
$-A_{l,n}$ below $T$ is at most $O_n(1+\sqrt T)$. Dropping the divergence
constraint gives the three scalar Dirichlet problems of orders
$|n-1|,n,n+1$ for $u_r-\ii u_\tht,u_z,u_r+\ii u_\tht$, respectively.
An order $m$ contributes $m^2\int_0^1 |f|^2\dd r/r$ only for $m>0$.
The radial eigenvalues are
squares of Bessel zeros shifted by $L$. The zeros above one are separated
by a fixed positive distance, by the equation for $\sqrt x J_m(x)$
and the interval Poincar\'e inequality (the potential
$1-(m^2-1/4)/x^2$ is at most $5/4$ there).
Bounded gaps beyond any threshold would force at least linear counting growth.
Hence $\nu A_{l,n}$ has a gap wider than twice the norm of the
bounded perturbation. Put the left side of a rectangle at its midpoint
and the other three sides far to the right, above and below, enclosing
at least one eigenvalue. On the boundary the distance to the spectrum
exceeds the perturbation norm, so a Neumann series gives invertibility
throughout the straight homotopy. The Riesz projection retains positive
rank. Finally, for an eigenvalue,
\begin{equation}\label{nr}
 \re s\le1-\nu\big[L+\max(j_0^2,(n-1)^2)\big],\qquad
 |\im s|\le l+1 .
\end{equation}
Indeed the production term is bounded in modulus by $\norm u^2$
since $2r|u_r u_z|\le |u|^2$. For $n\ge1$ the angular estimate follows
from the same three scalar components, and $j_0^2>1$ suffices for
$n=0$. These bounds on the numerical range and compact resolvent
justify the maximum defining $m$.

\subsection{An energy margin for nonzero angular orders}
For $n\ge1$ the symmetric part of the generator at $R=81$ is represented by
\[
 E_l u=P_{l,n}\big(\lap_l u/81+r(u_z e_r+u_r e_z)\big).
\]

Put $\lambda_0=-1/2000$, $\Lambda=1-5.78/81$ and, in increasing
order of $n=1,\ldots,10$, take
\[
 a_n=8.74,\ 8.74,\ 8.74,\ 8.56,\ 8.13,\ 7.56,\ 6.79,\ 5.75,\ 4.25,\ 1 .
\]
\begin{computation}\label{energy}
For $1\le n\le10$, $E_0$ has no eigenvalue in
$[\lambda_0,\Lambda]$ and $\lambda_0$ is not an eigenvalue of $E_l$
for $0\le l\le a_n$.
\end{computation}
The test encloses a three by three wall determinant, first along the
spectral interval and then along the frequency interval.
Section~\ref{energyproof} derives its series and the interval test.
The independent checker and all ten covers are in \code{certificates/energy/}
at the repository root.

Here and below $j_0^2>5.78$. For example at $x=240417/100000$
the sum $\sum_{k=0}^{13}(-x^2/4)^k/(k!)^2$ is greater than
zero and bounds $J_0(x)$ below. On $(0,x]$, $J_1$ is positive
by its first two terms, so $J_0$ has not yet vanished.
The upper numerical bound \eqref{nr} for $E_l$ is less than $\Lambda$.
The number of eigenvalues above $\lambda_0$ is constant on each
certified interval. Indeed use the rectangle
$[\lambda_0,\Lambda+1]+\ii[-1,1]$ and the continuous inverses
\eqref{block} with the symmetric production in place of the flow terms.
On ambient data $(f,0)$ the velocity part is the resolvent preceded
by $P_{l,n}$, since gradients are absorbed into the pressure.
Integration gives norm-continuous projections on the ambient space,
zero on gradients and equal to the spectral projections on the
solenoidal space. Their rank is therefore constant, initially zero.
For $n\ge11$, or $1\le n\le10$ and $l\ge a_n$,
$L+\max(5.78,(n-1)^2)>81$ (the minimum at the ten cutoffs is
$82$ at $n=10$). It follows by decreasing $R$
in the quadratic form that all these modes are strictly stable for
$R\le81$.

\subsection{First crossing}
Suppose now that at fixed $n,l$ with $l>0$ some $R$ admits an
eigenvalue with nonnegative real part. Take the infimum of such $R$.
By \eqref{nr} any such pair satisfies
\[
 R\ge L+\max(j_0^2,(n-1)^2),\quad 0\le\re s\le1,\quad |\im s|\le l+1 .
\]
Take a bounded sequence of such $R$ tending to the infimum and pass
to a limit in $s$. Openness of invertibility in \eqref{block} makes
the limit spectral. If $\re s>0$ there, take a small circle in the
open right half-plane isolating it. The block inverses converge
uniformly on the circle as $R$ tends to the infimum from below. Their
velocity integrals on the fixed solenoidal space give Riesz projections
converging in norm, hence of the same positive rank, a contradiction.
Thus the limiting eigenvalue is neutral. At this value of $R$ we have
\begin{equation}\label{cross}
 \kappa=lR,\qquad s=-\ii lc,\quad c\in\R,\qquad
 l^3\le\kappa,\quad
 l\big[L+\max(5.78,(n-1)^2)\big]\le\kappa .
\end{equation}
For $n\ge1$ we also have $\kappa>81l$.
The function $W=r u_r$ cannot vanish identically, since otherwise
the energy production is zero.

\subsection{Radial equations}
Define $U=x_\perp\cdot(\lap_l u)_\perp$ and
\[
 N=n^2+Lr^2,\quad \gamma=n^2/N,\quad
 D_r=\partial_r^2+r^{-1}\partial_r-N/r^2,\quad
 a=2rL/N,\quad b_0=4Ln^2/N^2 .
\]
Put $D_1=D_r-a\partial_r$, $W_1=D_1W$, $Y=U-W_1$.
Primes here denote $d/dr$. Divergence, radial momentum and the product rule give
\[
 D_r p=4\ii l W,\quad (s+\ii lV)W+rp'=\nu U,\quad
 D_rW=U-2\ii l u_z .
\]
Hence $Y=2\ii l u_z+aW'$. At $r=1$ we have $W=W'=Y=0$, using
$W'=-\ii n u_\tht-\ii lr u_z$. At the axis smooth angular scalars
have Taylor powers $r^{n+2j}$ by rotation of homogeneous polynomials.
For $W,U$ the constant term also vanishes when $n=0$.
The apparent term of order $r^{n-2}$ in $D_1W$ cancels for $n\ge1$.
For $n=0$, the radial vector Laplacian gives
$U=(D_r-2r^{-1}\partial_r)W=W_1$.

The two equations we need are
\begin{align}
 \ii\kappa(V-c)Y&=D_rY+aY'-b_0 W_1+4\ii\kappa\gamma W,\label{F1}\\
 \ii\kappa(V-c)W_1&=D_1(W_1+Y)-4\ii\kappa\gamma W .\label{F2}
\end{align}
Indeed $D_1(rp')=4\ii lrW'+8\ii l\gamma W$ and
$D_1(VW)=VW_1-4rW'-4\gamma W$, giving \eqref{F2}.
Applying $\lap_l$ before radial contraction instead cancels
$-4\ii lrW'$ against $r(D_r p)'$. The viscous term after division
by $\nu$ is $2D_r U-D_r^2W$, by the product rule on $\lap_l u$.
Subtract \eqref{F2} and use
$D_r^2=(D_r+a\partial_r+b_0)D_1$, obtained by differentiation
using $(ra)'=rb_0$. This gives \eqref{F1}. Only the implication from
a velocity eigenfunction to this system will be used.

\section{Axisymmetric waves}\label{axis}
Suppose $n=0$. Then $\gamma=Y=0$. Passing to $x=r^2$ and writing
$\psi=W/r$, $\Omega_{\rm ax}=W_1/r$, define
$\mathcal B f=4(xf')'-(1/x+L)f$, with primes now in $x$.
Equation \eqref{F2} and the definition of $W_1$ give
\[
 \BB\Omega_{\rm ax}=\ii\kappa(1-x-c)\Omega_{\rm ax},\qquad \BB\psi=\Omega_{\rm ax} .
\]
Let $\BB J=0$ with $J\sim\sqrt x$ at zero. The regular solutions of
these homogeneous scalar equations are multiples of $\sqrt x$ times
a convergent power series with constant term one. Indeed substitution
gives divisor $4j(j+1)$ at order $j\ge1$ with an affine potential
coupling only the preceding two terms, and a second solution by
reduction of order grows as $x^{-1/2}$. Thus $\Omega_{\rm ax}$ has nonzero
leading coefficient, since $\Omega_{\rm ax}=0$ and the two wall data for $\psi$
would give $W=0$. Integrating by parts gives the necessary condition
\begin{equation}\label{vanish}
 \int_0^1\Omega_{\rm ax} J\dd x=4[x(\psi'J-\psi J')]_0^1=0 .
\end{equation}
We show that the last part of this integral dominates all the rest.

\subsection{Growth away from a zero of the potential}
Put $F=|\Omega_{\rm ax}|^2$, $G=x\im(\Omega_{\rm ax}'\overline{\Omega_{\rm ax}})$. Then
\[
 (xF')'=2x|\Omega_{\rm ax}'|^2+(1/x+L)F/2,\qquad
 G'=\kappa(1-x-c)F/4 .
\]
Hence $F$ increases strictly, and $J$ is positive and increasing by
the same argument. On an interval $[a,b]$ of length $d$ where
$|1-x-c|\ge Q>0$, the derivative $G'$ has constant sign and modulus
at least $m_0=\kappa Q F(a)/4$. On any subinterval of length $h$,
$\int G^2\ge h^3m_0^2/12$, by integrating
$(G(s)-G(t))^2\ge m_0^2(s-t)^2$ twice and dividing by $2h$.
On the first half ($h=d/2$) of $[a,b]$ use $(xF')'\ge2G^2/F(b)$.
Throughout the second half $F'$ exceeds the integral of this lower
bound over the first half, since $x\le1$. Consequently
\[
 F(b)^2\ge \kappa^2 Q^2 d^4 F(a)^2/1536 .
\]
As $13^4>16\cdot1536$, travelling backwards a distance
$D_Q=13/\sqrt{\kappa Q}$ at least halves the modulus of $\Omega_{\rm ax}$.
Subdivide backwards from $b$ into such lengths and one remainder.
Summing the geometric series gives
\begin{equation}\label{halving}
 \int_a^b|\Omega_{\rm ax}|\dd x\le2D_Q|\Omega_{\rm ax}(b)|,\qquad
 |\Omega_{\rm ax}(a)|\le2^{-\lfloor d/D_Q\rfloor}|\Omega_{\rm ax}(b)|.
\end{equation}

Choose $y$ as large as possible subject to
$y\le5/8$, $\lambda=y\sqrt{\kappa(y+|c|)}\le56$.
Set $e=1-y$. We claim
\begin{equation}\label{inside}
 \left|\int_0^e\Omega_{\rm ax} J\dd x\right|\le B_* y|\Omega_{\rm ax}(e)|J(e),
 \qquad B_*=\begin{cases}3/5&y=5/8,\\6&y<5/8.\end{cases}
\end{equation}
For the first case use monotonicity. In the second write $b=|c|/y$.
For $0\le x_0\le e$, on $[0,x_0]$ discard a central interval $|1-x-c|<y$ of length at
most $2y$, bounding its integrand by the final modulus. On the other
two parts use \eqref{halving} with $Q=y$. This gives
\[
 \int_0^{x_0}|\Omega_{\rm ax}|\dd x\le
 y\big(2+(52/56)\sqrt{1+b}\big)|\Omega_{\rm ax}(x_0)|.
\]
Taking $x_0=e$ suffices for $b\le4$. Otherwise use $Q=|c|/2$
on $[x_0,e]$, $x_0=\max(0,1-|c|/2)$. Here
$D_Q/y=(13/56)\sqrt{2(1+b)/b}<1/2$. This part costs at most
$y|\Omega_{\rm ax}(e)|$. If $x_0>0$ the length is at least $yb/4$, reducing
the preceding bound by a factor at most $2^{1-b/2}$. The product of
this factor and $2+\sqrt{1+b}$ decreases from less than three at
$b=4$. This proves \eqref{inside}.

\subsection{The last interval}
Use $s_1=(x-e)/y$, a dot for its derivative, $w=y/(y+|c|)$,
$b_1=ly$ and $\epsilon=\operatorname{sgn}c$ (either sign at zero).
Write $\widetilde F(s_1)=F(e+ys_1)$ for $F=\Omega_{\rm ax},J$.
Then $b_1^3\le\kappa y^3\le56^2<15^3$ and
\[
 (x\dot{\widetilde\Omega}_{\rm ax})^{\displaystyle\cdot}
  =\tfrac14\big(y^2/x+b_1^2+\ii\lambda^2
       [w(1-s_1)-\epsilon(1-w)]\big)\widetilde\Omega_{\rm ax} .
\]
The $\widetilde J$ equation omits the imaginary term. Let $A,B$ be the two
solutions for $\widetilde\Omega_{\rm ax}$ with initial pairs $(f,x\dot f)$ equal to
$(1,0),(0,1)$, and $C,D$ the corresponding pair for $\widetilde J$. Define
\[
 \begin{pmatrix}a&f\\g&h\end{pmatrix}
 =\int_0^1\binom A B\begin{pmatrix} C&D\end{pmatrix}\dd s_1 .
\]

\begin{computation}\label{zero}
For both signs, $0\le w\le1$, $0\le b_1\le15$, and either
$0\le y\le5/8$, $\lambda=56$, $B_*=6$, or
$y=5/8$, $0\le\lambda\le56$, $B_*=3/5$, one has
\[
 \re(a\bar g)>B_*|g|,\quad
 \re(a\bar h+f\bar g)>B_*|h|,\quad \re(f\bar h)>0 .
\]
\end{computation}
The four bisection trees in \code{n0-real/real.log} have
$176\,982$ leaves. The replay in \code{replay/axisymmetric.cpp}
forces the $\widetilde\Omega_{\rm ax}$ equation by a homogeneous
$\widetilde J$ column and uses the bilinear concomitant without
conjugation (Section~\ref{integrals}). It checks both children at
each split. All leaves pass in \code{replay/zero.log}.

Divide the last integral in $x$ by $y\Omega_{\rm ax}(e)J(e)$. The result is
$a+fd+p(g+hd)$ with
\[
 p=e\dot{\widetilde\Omega}_{\rm ax}(0)/\widetilde\Omega_{\rm ax}(0),
 \qquad d=e\dot{\widetilde J}(0)/\widetilde J(0).
\]
Here $\re p\ge0$ and $d$ is real and nonnegative. Multiply by
$\overline{g+hd}$ and take real parts. The $p$ term contributes
$|g+hd|^2\re p\ge0$. The other terms exceed $B_*(|g|+d|h|)$ by
Computation~\ref{zero}. This also rules out $g+hd=0$, so division
gives modulus greater than $B_*$, contradicting \eqref{inside}
and \eqref{vanish}.

\section{Bounds for the remaining waves}\label{bounds}
From here on $n\ge1$. Use subscript $m$ for measure $r\dd r/N$
and normalise by
\[
 E(W)=\int_0^1\left(\frac{r|W'|^2}{N}+\frac{|W|^2}r\right)\dd r=1 .
\]
Write $w_1=\norm{W_1}_m$, $u_1=\norm Y$,
$A=4\kappa+4Lw_1/n$, $d=\operatorname{dist}(c,[0,1])$.
The estimates used in both remaining ranges are
\begin{align}
 w_1&\ge n,\qquad nw_1^2\le\kappa+u_1w_1,\qquad
 (j_n^2+L)u_1\le A,\label{bounds1}\\
 -2/n^2-u_1w_1/(n\kappa)&\le c\le
 1+\ind{n=1}/16+u_1w_1/(n\kappa),\label{bounds2}\\
 \kappa d u_1&\le A+(l/n)\sqrt{Au_1}\qquad(d>0).\label{bounds3}
\end{align}
To see this, $rD_1f/N=(rf'/N)'-f/r$ gives
$1=-\ip{W_1}W_m\le w_1\norm W_m\le w_1/n$.
Pair \eqref{F2} with $W$ in the weighted measure. Two integrations
by parts on the right have zero boundary terms. Put
$X=-2\int_0^1r^2W'\overline W\dd r/N$.
Then $w_1^2=\kappa\im X-\re\ip Y{W_1}_m$.
By Cauchy--Schwarz and $r^3/N\le1/(n^2r)$,
\[
 n|X|\le2\norm{\sqrt{r/N}\,W'}_{L^2(\dd r)}
 \norm{W/\sqrt r}_{L^2(\dd r)}\le E(W)=1 .
\]
Using $\re X=2\int_0^1 n^2r|W|^2\dd r/N^2$ in the imaginary
part yields
\begin{equation}\label{speed}
 c=\int_0^1\left[V\frac{r|W'|^2}N+
 \left(V-\frac{2n^2r^2}{N^2}\right)\frac{|W|^2}r\right]\dd r
       +\frac{\im\ip Y{W_1}_m}{\kappa}.
\end{equation}
Both multipliers lie in $[-2/n^2,1]$. The extra $1/16$ in
\eqref{bounds2} permits the same endpoints as in the box cover.

For \eqref{F1} paired with $Y$, the real part of the drift is
$-\ip{b_0Y}Y/2\le0$. Since $b_0\sqrt N\le4L/n$ and
$\norm{\gamma W}\le1$,
\[
 (j_n^2+L)u_1^2\le
 \int_0^1(r|Y'|^2+N|Y|^2/r)\dd r\le Au_1.
\]
The imaginary part outside $[0,1]$ gives \eqref{bounds3} by
$a\le l/n$ and the same estimate on the forcing. When $u_1=0$
the conclusion holds directly.

For $\kappa\le.011$, $L\le\kappa^{2/3}<.05$ and $j_n^2\ge n^2$
give $u_1/w_1\le4\kappa+4L$. Hence
$n\le\kappa/w_1^2+u_1/w_1<1$, a contradiction.
If $n\ge34$ and $\kappa\le n^3/4$,
$u_1\le n+4w_1/n$. Division by $nw_1^2$ in \eqref{bounds1}
would give $1\le1/4+1/n+4/n^2$. This excludes every $n\ge35$
for $\kappa\le10000$. For $\kappa\ge10000$ we have $n^3<4\kappa$,
also immediate for $n\le33$, whence by $l^3\le\kappa$
\begin{equation}\label{large}
 k=\sqrt{n^2+L}<1.89\kappa^{1/3},\qquad |c|\le3 .
\end{equation}
Indeed if $|c|>3$ then $d>2$. Young's inequality in \eqref{bounds3}
gives $u_1\le(2+L/(n^2\kappa d))A/(\kappa d)\le1.1 A/\kappa$.
Thus $u_1\le4.4+.205w_1$ and \eqref{bounds1} yields
$w_1\le1.2\sqrt\kappa$ by substitution in the quadratic inequality.
Then $u_1w_1/\kappa\le.0528+.2952=.348$, contradicting \eqref{bounds2}.

\section{Two spaces of boundary data}\label{planes}
In $x=r^2$ use the Euler derivative $\theta=2x\partial_x$, $\Omega=W_1$,
$\alpha_0=2Lx/N$, $\beta=2\alpha_0\gamma$, and
\[
 m_c=\ii\kappa x(1-c-x),\qquad \MM=N+m_c,\qquad b_c=4\ii\kappa x\gamma .
\]
The subscript on $m_c$ distinguishes this coefficient from the
spectral maximum. Equations \eqref{F1}--\eqref{F2} become
\begin{align}
 \theta^2Y&=\MM Y-\alpha_0\theta Y+\beta\Omega-b_cW,\notag\\
 \theta^2\Omega&=(\MM-\beta)\Omega-m_cY+2\alpha_0\theta Y+
                  \alpha_0\theta\Omega+2b_cW,\label{six}\\
 \theta^2W&=NW+\alpha_0\theta W+x\Omega .\notag
\end{align}
The wall data $Y=W=\theta W=0$ form a three-dimensional subspace
of the six-dimensional state space. At the axis the regular solutions
likewise form a three-dimensional space. We call these spaces, and
their images under continuation, the wall and regular planes.

For the state $q=(Y,\Omega,W,\theta Y,\theta\Omega,\theta W)^{\mathsf T}$
the system $\theta q=(A_0+O(x))q$ has leading matrix
\[
 A_0=\begin{pmatrix}0&I\\ n^2 I&0\end{pmatrix}.
\]
After extracting $x^{n/2}$ the initial columns are
$\binom I{nI}$ and the divisors $(n+2j)I-A_0$ are invertible for
$j\ge1$. Section~\ref{series} gives convergence.
The six entries of this state for a mode in \eqref{mode}, divided by
$x^{n/2}$, have limits by the Taylor orders in Section~\ref{reduction}.
The lower limiting triple is $n$ times the upper one. Subtract the
series with these data. The projections $q_+,q_-$ of the divided
difference on the two eigenspaces satisfy
\[
 q_+'=B_1(x)(q_+,q_-),\qquad q_-'+nq_-/x=B_2(x)(q_+,q_-)
\]
with bounded matrices $B_i$. Integrate the first equation from zero
and the second with kernel $(s/x)^n$. On $[0,\delta]$ the supremum
norm of the pair is bounded by a constant times $\delta$ times itself,
so the difference vanishes. Thus every candidate belongs to the
regular plane. The poles at zero and (for $L>0$) at $-n^2/L$
lie outside the simply connected open right half-plane in $x$.
Uniqueness of analytic continuation lets us compare the same two
planes anywhere in it.

\subsection{A system with simple poles}
For a positive scale $r_*$ constant along a trajectory use the state
\begin{equation}\label{state}
 (Y,\Omega,Z_0,D_0,T_0,F_0)=
 (Y,\Omega,r_*W,\theta Y-\alpha_0\Omega,\theta\Omega+\alpha_0\Omega,
     r_*\theta W).
\end{equation}
Since $\theta\alpha_0=\beta$, the double pole cancels. With
$H_{\rm aux}=\alpha_0(D_0+T_0)+b_c Z_0/r_*$ we obtain
\begin{align}
 \theta Y&=D_0+\alpha_0\Omega,&
 \theta\Omega&=T_0-\alpha_0\Omega,& \theta Z_0&=F_0,\notag\\
 \theta D_0&=\MM Y-H_{\rm aux},&
 \theta T_0&=\MM\Omega-m_cY+2H_{\rm aux},&
 \theta F_0&=NZ_0+x r_*\Omega+\alpha_0 F_0 .\label{simple}
\end{align}
After division by $2x$ the matrix has only simple poles at $0$ and
at $N=0$, and an affine polynomial part. This is the system used for
all the finite transfers below.

\section{The bounded range of the product}\label{compact}
Let $\kappa_b$ be the nearest binary64 number to $.01$.
The exclusion up to $.011$ overlaps $[\kappa_b,10000]$ and both
arguments apply at $10000$. Since $34^3<40000<35^3$, the order
bound of Section~\ref{bounds} retains $34$ at the upper end. The
cover includes the redundant order $35$. Denote by $\mathcal T_n$ the closed boxes in
$(\kappa,L,c)$ of order $n$ in \code{wall-scalar/check/tiles.txt.gz}.
Coordinates mean the exact binary64 endpoints obtained on input.

\begin{computation}\label{tiling}
Every triple satisfying \eqref{cross}, $\kappa>81l$ and
\eqref{bounds1}--\eqref{bounds3} for a normalised candidate in this
range belongs to the union of the $\mathcal T_n$ at its order.
There are $37\,554$ boxes in total.
\end{computation}
\begin{proof}[Verification]
The checker \code{wall-scalar/tiling.py} starts from the rectangle
$[\kappa_b,10000]\times[0,\max(L_m,L_t)]$, where $L_m$ is the
largest tile endpoint in $L$ at this order and $L_t$ is computed as
$1.0001(10000/81)^2+1$. Throughout the file $L_m<612$ and
$L_t>15244$, safely above $(10000/81)^2$.
It splits closed cells with one shared endpoint. For a cell
$[\kappa_0,\kappa_1]\times[L_0,L_1]$, the first test is whether
either lower bound on $\kappa$ from \eqref{cross} and $\kappa>81l$
already exceeds $\kappa_1$ at $L_0$.

For a second test take $\mu=n^2 j_n^2/(n^2+L_1)$.
Radial Dirichlet comparison gives
$1\ge j_n^2\norm W^2/(n^2+L_1)\ge\mu\norm W_m^2$.
Thus $w_1\ge\sqrt\mu$ and a candidate requires
\[
 1-\frac{\kappa_1}{n\mu}\le\frac{u_1}{nw_1}\le
 \frac{4(\kappa_1/\sqrt\mu+L_1/n)}{n(j_n^2+L_0)} .
\]
A strict reverse inequality excludes the cell.

Otherwise use only boxes whose first two intervals contain the entire
cell. Merge touching or overlapping speed intervals and take a connected
component containing $[0,1]$. Test both ends of this same component. At each end let $d$ be its distance
from $[0,1]$ and $b$ the corresponding allowance $2/n^2$ or
$\ind{n=1}/16$. Require $d>b$ and set
\[
 w^2=\kappa_1/n+\kappa_0(d-b),\qquad
 u=n\kappa_0(d-b)/w,\qquad A_0'=4\kappa_1+4L_1w/n .
\]
At or beyond that endpoint $u_1w_1\ge uw$. If $w_1\le w$ this
implies $u_1\ge u$ and $w_1/u_1\le w/u$. If $w_1>w$, then
$u_1/w_1\ge n-\kappa_1/w_1^2>u/w$, giving the same conclusions.
In particular $A/u_1\le A_0'/u$. By \eqref{bounds1} and
\eqref{bounds3} it suffices at each end to verify one of
\[
 (j_n^2+L_0)u>A_0',\qquad
 \kappa_0 d u>A_0'+\sqrt{L_1 A_0' u}/n .
\]

Interval operations at 30 decimal places enclose the comparisons. A proposed lower bound
for $j_n$ is verified by testing positive signs of $J_n$ at equally
spaced nodes up to it, with spacing at most three from zero.
After removal of the leading factor the series has successive ratios
$-x^2/(4j(n+j))$. The checker stops on a negative term in the decreasing
range and uses exact rational sums. Consecutive zeros of
$\sqrt x J_n(x)$, including the initial zero, are more than $\pi$
apart by its differential equation and interval Poincar\'e, since
$n\ge1$ and the boundary term at zero vanishes. Positive zeros are
simple. The signs therefore suffice. The return
\code{wall-scalar/check/tiling.log} has no uncovered cell in any of
the 35 tests and detects a deleted box.
\end{proof}

\begin{computation}\label{compacttest}
On every box of Computation~\ref{tiling}, the regular and wall
planes of \eqref{six} at $x=1/2+3\ii/16$ intersect only in zero.
\end{computation}
\begin{proof}[Verification]
Use straight segments from zero and one to this point. The two
programs in \code{compact-plane/} transfer \eqref{state} with the
same scale on both paths within each test. The final row weights coincide.
The initial regular step
ends at $1/1024$ of the segment. The wall columns are the coordinate
vectors for $\Omega,D_0,T_0$. Section~\ref{series} bounds the errors
in the series and changes of basis.

In \code{direct.cpp} (degree 19) the scale is a power of two near $\sqrt\kappa$.
Let $A,W_b$ be the resulting six by three bases. For a proposed
matrix $J$ the program bounds $|J[A\ W_b]-I|$ entrywise by $Q$
and verifies $Qv<v$ for a positive vector $v$. This proves invertibility
by contraction in the weighted maximum norm. The controls duplicate
one and then all three regular columns in the wall block.

For the second test \code{guard-build.sh} compiles the degree-21
verifier generated by \code{guarded.py} from \code{verify.cpp},
\code{flow.py}, \code{bounds.hpp} and \code{contour/core/plane.hpp}.
Its affine box covers centre and half-width rounding and both paths
use the same enclosed $\sqrt\kappa$ as scale. See
Section~\ref{compactarith} for the $10^{-140}$ pad and the $24U,8U$
product allowances. Write the regular basis as $P\binom I G$ in an
invertible frame $P$. After the graph test of Section~\ref{graphs}
the verifier checks
\[
 X=[-G\ I]P^{-1}W_b,\qquad |I-XJ|v<v
\]
in dimension three. Its projection has precisely the regular plane
as kernel. The controls reject equal planes and a zero
projected row. Either strict comparison suffices.

The sixteen pairs of \code{direct} and \code{guard} logs, indexed
from 0 to 15, cover the same box identifiers with identical endpoint
bits. The direct tests use $88\,974$ leaves. The second verifier
reads the split directions and makes $28\,107$ further splits. Both children
include the cutting point. The checks in \code{feed.py} and
\code{collect.py} require complete trees (a truncated tree must
fail), the exact residue classes of identifiers modulo sixteen, the
node counts, disjoint coverage and matching input and source digests.
\end{proof}
A nonzero solution cannot have zero state at a regular point. This
excludes the entire bounded range.

\section{A separating form for large products}\label{separate}
Suppose $\kappa\ge10000$. We compare the planes along a complex
path. The form is a difference of weighted squares on four fast
coordinates plus a Hermitian form on two slow coordinates.

Put $h=\kappa^{-1/2}$, $d=1-.36\ii$. Use the following constants,
with the second choice confined to $n=1$.
\[
\begin{array}{c|ccc}
 &t_0&\eta&\tau\\ \hline
 k^2\ge3&1/2&.36&1.65\\
 k^2<3&3/8&.6&.55
\end{array}
\]
Our path, parametrised towards the wall, is
\[
 x=t(1+\ii\eta)\quad(0<t\le t_0),\qquad
 x=1-yd,\quad y=1-t\quad(t_0\le t\le1).
\]
The two expressions agree at the join. Write $y_0=1-t_0$,
$a=y+|c|$, $a_0=y_0+|c|$, $\lambda=y\sqrt a/h$ and $v=1/\lambda$.
Stop the outward comparison at the largest $y_e\le y_0$ with
$\lambda(y_e)\le128$. Thus either we stop at the join or we follow
the second segment until $\lambda=128$. At the match
$35<\lambda\le128$, with $49<\lambda$ for the smaller $k$, since
$\lambda(y_0)\ge100 y_0^{3/2}$.

\subsection{Coordinates}
All complex square roots have positive real part. Here $\re N>0$,
and $\MM$ avoids the nonpositive real axis because
$\re(\MM/x)=n^2\re(1/x)+L+\kappa\im x>0$.
Define
\begin{align*}
 \rho&=m_c/\MM,& R_b&=b_c/\MM,& S&=-R_b(2-\rho),& C&=x/\MM,\\
 A&=Y-R_bW,& B&=\Omega-SW,&
 A_1&=\theta Y-R_b\theta W,& B_1&=\theta\Omega-S\theta W .
\end{align*}
The slow coordinates are
\[
 Z=W-C(B+\rho A),\qquad T=\theta W-C(B_1+\rho A_1).
\]
They recover $W,\theta W$ by back substitution. For the fast ones put
\begin{align*}
 f_0&=A+A_1/\sqrt{\MM},& f_2&=A-A_1/\sqrt{\MM},\\
 g_1&=B+B_1/\sqrt{\MM},& g_3&=B-B_1/\sqrt{\MM},\\
 f_1&=g_1-\rho f_2/4,& f_3&=g_3-\rho f_0/4 .
\end{align*}
These changes are invertible. Let $m_0=\sqrt{n^2+Lt}$ and
$f=\min(1,m_0^2/49)$. The fast contribution to the form $\mathcal Q$
is
\begin{equation}\label{fast}
 \frac{100}{D_f^2}
 \big(16|f_0|^2+|f_1|^2-(1+9f)(16|f_2|^2+|f_3|^2)\big).
\end{equation}
To this add a form on $(Z/h,T/(D_s h))$. We specify a Hermitian
matrix by the triple $(p,o,q)$ representing
$p|z|^2+2\re(\bar z o u)+q|u|^2$ on $(z,u)$.

\subsection{Coefficients of the form}
On the first segment set $D_f=8m_0$, $D_s=m_0$, $H_0=N/m_0^2$.
The slow triple is
\begin{equation}\label{firstform}
 \left(-.75f,\quad 1.3\left(\frac1{\sqrt{H_0}}+
       \frac{\ii\tau(1-f)}N\right),\quad-\frac{.75f}{|H_0|}\right).
\end{equation}
On the second segment put
\[
 s_0=n^2/k^2,\quad G=1-y(1-s_0),\quad H=N/k^2,\quad
 J=\sqrt{Ga/a_0}\big(.4+7.6(y/y_0)^{3/2}\big).
\]
Here $D_f=kJ$, $D_s=k$. Write $v_J=v(y_0)=h/(y_0\sqrt{a_0})$.
For $k^2\ge3$ use
\begin{align}
 p&=-.75f+6.5(1/y-2)/k^2
       -\ind{k\ge100}4(1-2y)(1/128-v),\notag\\
 o&=1.3\left(\frac1{\sqrt H}+
            \frac{3.3\ii y(1-f)}{k^2\sqrt G H}\right),\label{secondform}\\
 q&=-.75f(.35+1.3y)/|H|+.75(v-v_J).\notag
\end{align}

For $k^2<3$ the weights near the join need a different interpolation.
Write $z_1=1-y/y_0$, $B_c=y^2/(y^2+c^2)$, $u=1/k$,
$m_*^2=1+3L/8$, $N_*=1+L(3/8+9\ii/40)$, $f_*=m_*^2/49$,
$I_*=k/\sqrt{N_*}$. The slow triple is $(F/y,O,E+.75(v-v_J))$,
where
\begin{align}
 F&=-.75y_0 f_*+u^2 C_0,\notag\\
 O&=1.3\left(I_*+\frac{.55\ii(1-f_*)k}{m_*N_*}\right)
                  +u(C_1+\ii C_2),\label{smallform}\\
 E&=-.75f_*|I_*|^2-.015 z_1+yuC_3 .\notag
\end{align}
For $c\ge0$ use $(a_1,a_2)=(3,3)$, for $c<0$ use $(0,2)$.
In terms of Bernstein polynomials $B_{ij}(z)=\binom ij z^j(1-z)^{i-j}$,
\[
 C_j=\sum_{a=0}^{a_1}\sum_{b=1}^{a_2}
       c_{jab}B_{a_1a}(B_c)B_{a_2b}(z_1).
\]
The coefficients are the exact binary64 entries, in lexicographic order
of $(j,a,b)$, of \code{poscoef} and \code{negcoef}, respectively, in
\code{contour/low/coeff.hpp}. For reproducibility their decimal inputs
are given below, with a factor $10^{-5}$ understood
before rounding.
\begin{center}\scriptsize
\begin{tabular}{@{}r|rrrrrr@{}}
\toprule
$j$&\multicolumn{6}{c}{$c\ge0$, six entries per line}\\\midrule
0&296985&63713&41606&803179&45048&120915\\
 &249377&201851&97449&91233&165425&78453\\
1&82839&-10942&-122291&79226&-192261&-111884\\
 &49896&-50318&-52123&-5894&-38280&-170203\\
2&-56403&148370&76003&-16061&101371&64524\\
 &14189&45366&24929&-11623&-7533&63413\\
3&13177&-30213&-68511&54303&-111201&-79777\\
 &-32659&-16157&21749&-11385&-58641&-178696\\\midrule
 &\multicolumn{6}{c}{$c<0$, two entries per row}\\\midrule
0&147209&133688\\1&11089&-136179\\2&-3425&48296\\3&-19040&-129409\\
\bottomrule
\end{tabular}
\end{center}
At $k^2=3$ use the ordinary path and at $k=100$ include the
correction. The joins are $1/2+.18\ii$ and $3/8+.225\ii$.
There $m_0=k\sqrt G$, $H_0=H/G$, $J=8\sqrt G$, $v=v_J$.
The fast scales agree. The first slow vector is $D$ times the
second, $D=\diag(1,G^{-1/2})$. Thus the slow matrix on the
second segment must equal $D^*P_{\rm first}D$, with $P_{\rm first}$
given by \eqref{firstform}. On the ordinary path this follows from
$3.3y_0=1.65$ and $.35+1.3y_0=1$. On the smaller path every $C_j$
vanishes there, $m_*=m_0$ and $k/m_*=G^{-1/2}$, giving the same
identity. The correction for $k\ge100$ vanishes at the ordinary
join since $1-2y_0=0$, and at a distinct match since $v=1/128$.
For each fixed parameter triple the form is continuous and piecewise
$C^1$, with one-sided derivatives at saturation. No continuity in
$k$ across the switches is needed.

\subsection{Three sign tests}
Write $v_a=\max(\sqrt\kappa\,t,\sqrt{\kappa t|1-c|})$ on the first
segment. If $n\le6$ let $t_*$ be the first time $m_0=7$ or $v_a=28$.
This occurs before the join since $\sqrt\kappa\,t_0\ge37.5$.
Both quantities are nondecreasing.

\begin{computation}\label{start}
For $1\le n\le6$ the form \eqref{fast}, \eqref{firstform} at
$t_*$ is positive definite on the regular plane. Put
\[
 (L_s,R_s,V_s)=(Lt_*,\sqrt\kappa\,t_*,\kappa(1-c)t_*).
\]
For $\eta=.36$, $\tau=1.65$ the test holds on the faces
$L_s=49-n^2$, $R_s=28$ or $V_s=\pm784$ of
$[0,49-n^2]\times[0,28]\times[-784,784]$.
For $\eta=.6$, $\tau=.55$, $n=1$, take the last three faces with
$L_s\le.75$. On these closed faces use the regular plane of the
scaled initial system of Section~\ref{steps}, including its
continuous extension to $R_s=0$.
\end{computation}
The first hitting rule gives exactly these alternatives since
$v_a^2=\max(R_s^2,|V_s|)$ at $t_*$ and $L_s<2(3/8)$ on the
smaller path. The scaled coefficients below need no physical
interpretation of independent $V_s$ at $R_s=0$.
The four faces for each of six orders and three additional faces
give 27 roots. The partitions in \code{contour/core/sections.log}
and \code{contour/low/axis.log} are checked by \code{replay/core.cpp}
on $4\,469$ leaves, using positivity of the restricted Gram matrix
as in Section~\ref{graphs}. See \code{replay/core.log}.
At $n=1$, $(L_s,R_s,V_s)=(48,12,156)$ the controls negate the
positive fast term and the mixed coefficient separately.

\begin{computation}\label{monotone}
Under \eqref{large} with $\kappa\ge10000$, the derivative
$\dd\mathcal Q/\dd t$ along \eqref{six} is positive definite on
the first segment wherever $m_0\ge7$ or $v_a\ge28$ and, if
$y_e<y_0$, on the second segment from the join to the match.
At a break take the one-sided derivatives of the positive-length
pieces being traversed.
\end{computation}
Section~\ref{charts} derives the finite matrices and their 83 parameter
boxes. The formal test \code{contour/identities.py} compares 78
generator and product identities. Using the same coefficient formulae
with an independent subdivision, \code{replay/derivative.cpp} records
$60\,619$ positive boxes and 456 excluded by necessary constraints in
\code{replay/derivative.log}.

\begin{computation}\label{end}
Under the same hypotheses, $\mathcal Q$ at $y_e$ is negative definite
on the wall plane.
\end{computation}
Here and in Section~\ref{wall} let $y=y_e$, $w=y/a$,
$\xi=ky$, $\chi=y/\lambda=h/\sqrt a$. We have
$\kappa y^3=\lambda^2 w$, hence
$\xi\le1.89(\lambda^2w)^{1/3}<49$. The following table gives all
13 initial boxes before intersection with necessary inequalities.
A ray means $\lambda=128$, $0\le y\le y_0$. A cap means $y=y_0$,
with $\lambda$ from 35 to 128, or 49 to 128 at the smaller join.
In every row $0\le w\le1$. Free $s_0$ ranges over $[0,1]$,
and at specified $n$ we take $s_0=n^2/k^2$.
\begin{center}\small
\begin{tabular}{@{}llllr@{}}
\toprule
Join and end&Sign of $c$&Frequency interval&Order&Boxes\\\midrule
Smaller, ray and cap&both&$1\le k\le1.732051$&1&4\\
Ordinary, ray&$-$&$0\le\xi\le49$&free $s_0$&1\\
Ordinary, ray&$+$&$[0,2],[2,49]$ in $\xi$&free $s_0$&2\\
Ordinary, cap&$-$&$.866\le\xi\le49$&free $s_0$&1\\
Ordinary, cap&$+$&$.866\le\xi\le2$&1, 2, 3&3\\
Ordinary, cap&$+$&$[2,8],[8,49]$ in $\xi$&free $s_0$&2\\
\bottomrule
\end{tabular}
\end{center}
The lower bounds on $\lambda$ for the caps follow from
$100(1/2)^{3/2}>35$ and $100(5/8)^{3/2}>49$. Cap and ray meet at
128. On the ordinary cap $\xi=k/2\ge\sqrt3/2>.866$, so $\xi<2$
forces $n\le3$. At $\xi=2$ the last row includes $n=4$. The speed
signs meet at $w=1$, where we use the positive choice.
The wall transfer in \code{replay/wall.cpp} uses
the trees from \code{contour/joint/} and \code{contour/low/}.
Of $448\,191$ leaves, $13\,783$ are excluded by necessary inequalities
and $434\,408$ pass the negative Gram test of Section~\ref{wall}.
In \code{replay/}, \code{small-neg.log} covers the two negative
small-join trees. The other eleven trees have 41 logs in all.
Each uses all residue classes of the leaf number, with the moduli
listed in \code{REPLAY.md}.

\subsection{Conclusion of the modal argument}
A nonzero solution has nonzero state throughout the open path.
For $n\ge7$ the form tends to zero at the axis since the state is
$O(x^{n/2})$ and the coordinate changes stay bounded for fixed
parameters. Integrate the strict derivative from a positive time to
$t_0/2$ and let the starting time decrease to zero. The form is then
nonnegative at $t_0/2$ and strictly positive at the join. For $n\le6$
start with Computation~\ref{start} at $t_*<t_0$. In either case
Computation~\ref{monotone} and continuity give strict positivity at
the match, including when $\lambda(y_0)=128$ or less and the join
itself is the match. This contradicts Computation~\ref{end} for a
common nonzero solution. Together with
Sections~\ref{axis} and \ref{compact} this proves $m(R,\alpha,n)<0$
for each mode.

\section{Uniform decay}\label{decay}
Fix $R>0$. For $n=0$ one has
\[
 W(r)=-\ii l\int_0^r t u_z(t)\dd t,\qquad
 |W(r)|\le lr\norm{u_z}/\sqrt2 .
\]
Integration in $r\dd r$ gives $\norm W\le l\norm{u_z}/2$, so $2|\ip W{u_z}|\le l\norm u^2$. On this angular type
the upper numerical bound improves to $-\nu j_0^2+l$.
This excludes a neighbourhood of $l=0$ for this order.

If a sequence of modal eigenvalues approached the imaginary axis,
then in the strip $\re s\ge-1$ we would have by \eqref{nr}
\[
 L+\max(j_0^2,(|n|-1)^2)\le2R,\qquad |\im s|\le l+1 .
\]
Extract one angular order and a convergent subsequence in $(l,s)$.
The preceding estimate excludes $(0,0)$ in $(l,n)$, and at $l=0$,
$n>0$ the triangular Stokes and heat equations exclude neutrality.
At every other limit \eqref{block} is invertible, since we have
excluded neutral modes. Its inverse exists nearby as well, a
contradiction. This proves $M(R)<0$.

For any fixed $\zeta$ with $\re\zeta>M(R)$ we claim
\begin{equation}\label{uniformres}
 \sup_{\alpha,n}\norm{(\zeta-\LL_{R,\alpha,n})^{-1}}<\infty .
\end{equation}
This is uniform in the modes for each fixed $\zeta$. Reflect to
$n\ge0$. The numerical range gives a bound of one when
$\nu[L+\max(j_0^2,(n-1)^2)]\ge2-\re\zeta$.
For $n=0$, $l\le(\re\zeta-M(R))/2$, use the improved estimate and
$M(R)\ge-\nu j_0^2$ (the axial heat mode counts in the supremum even at a frequency of measure zero) to obtain $2/(\re\zeta-M(R))$.
On the remaining compact sets use the continuous inverse of
\eqref{block}. For negative frequencies use the estimate with
$\bar\zeta$ after reflection and conjugation.

\subsection{The pipe operator}
On the infinite pipe $A=P\lap$ on $\calD(\LL_R)$ is negative
self-adjoint. To prove this, for $f\in\HH$ solve
\[
 \ip u v+\ip{\grad u}{\grad v}=\ip f v
 \qquad(v\in H^1_0\cap\HH)
\]
in this closed subspace of $H^1_0$ by coercivity. On each slab
$D\times(j-2,j+2)$, $j\in\Z$, the residual $f-u+\lap u$ is a
gradient $\grad p_j$. Indeed it annihilates the kernel of divergence
on $H^1_0$ of the slab by extension by zero. On a bounded domain
star-shaped with respect to a ball, divergence has a bounded right
inverse $L^2_0\to H^1_0$ on mean-zero data
\cite[(1.3) and Theorem 3.2, p.~9]{duran}. The slab is convex.
Using translates of one inverse and duality, we obtain
$\norm{p_j}_2\le C(\norm f_2+\norm u_{H^1})$ with mean removed.
All norms here are on the four-unit slab. Use translates also for
the cutoff and rounding below.

Choose a smooth axial cutoff $\varphi$ equal to one on $[j,j+1]$,
supported in $(j-3/2,j+3/2)$. Round off the slab ends outside its
support to obtain a smooth bounded domain. The Dirichlet Stokes
problem for $(\varphi u,\varphi p_j)$ has forcing
\[
 \varphi(f-u)-2\varphi'\partial_z u-\varphi''u+
       \varphi' p_j e_z
\]
and divergence $\varphi'u_z\in H^1$, of mean zero by integrating
$\grad\cdot(\varphi u)$ with zero trace. The smooth-domain estimate
of Section~\ref{op} now bounds $\norm u_{H^2}$ on the unit slab by
$C(\norm f_2+\norm u_{H^1})$ on the four-unit slab. Sum squares
using bounded overlap.
Now $u\in H^2$, and the local gradients agree on overlaps. Pressures
can be adjusted by constants successively along the pipe to give a
global gradient in $L^2$. It is orthogonal to $\HH$. To see the last
point directly, subtract the cross-sectional mean from the pressure.
The remainder is in $H^1$ by disc Poincar\'e. The axial derivative of
the mean is in $L^2(\R)$ and is approximated there by derivatives of
$H^1(\R)$ functions, by cutting out a shrinking neighbourhood of
frequency zero. Thus $(1-A)u=f$. As in the modal argument the
symmetric inverse has dense range, giving self-adjointness.
The disc inequality gives $A\le-j_0^2$.

The lower order part $B=\LL_R-\nu A$ satisfies
\[
 \norm{Bu}\le\norm{\grad u}+2\norm u
 \le\delta\norm{Au}+\big(2+(4\delta)^{-1}\big)\norm u
 \quad(\delta>0)
\]
by integration by parts. Since $\nu A$ generates an analytic
semigroup and the relative bound $\delta/\nu$ can be arbitrarily
small, \cite[Theorem III.2.10]{engel} gives analytic generation on
the same domain.

\subsection{Fourier decomposition and growth bound}
Fourier transform in $z$ and Fourier series in $\tht$ give the
orthogonal sum over $n$ of the direct integrals of $\HH_{\alpha,n}$.
Indeed, testing orthogonality to gradients against products of
compactly supported smooth frequency functions and a countable dense
set in $H^1(D)$ gives orthogonality to every $G_\alpha p$ off one
null set. The converse follows by integration. The projections are
measurable by Gram--Schmidt on these gradients, replacing a dependent
vector by zero. Rotations commute with the projections.

Let $\mathcal T$ act mode by mode on fields in the fibre domains
almost everywhere, requiring both the field and its modal image to
be measurable and square integrable. Plancherel for Cartesian derivatives and the wall
trace give inclusion of the transformed $\LL_R$ in $\mathcal T$.
Take a real $\zeta_0>1$ sufficiently large in the resolvent of
$\LL_R$. The fibre inverses are measurable by \eqref{block} and the
separate heat block, and bounded by $1/(\zeta_0-1)$. They give a
bounded inverse of $\zeta_0-\mathcal T$, as the images of the solution
field are $\zeta_0u-f$. Surjectivity for the smaller operator and
injectivity for the larger one imply equality of domains. The same
inverse construction using \eqref{uniformres} puts the whole half-plane
$\re\zeta>M(R)$ in the resolvent.

For uniformity in the period, also form the Hilbert direct sum of
the modal spaces over \emph{all} real $\alpha$ and integer $n$ with
counting measure. The diagonal Stokes operator on its maximal domain
is self-adjoint by the spectral theorem, or by the uniformly bounded
inverses at $\pm\ii$. Finite-support vectors are dense even in this
sum. Summing the gradient identity gives the same relative estimate
for $B$, so the perturbation theorem again gives an analytic
semigroup. By \eqref{uniformres} each $\re\zeta>M(R)$ gives an
inverse on the maximal modal domain, since the image of the solution
is $\zeta u-f$. At large real $\zeta$ inclusion, surjectivity on the
generator domain and injectivity on the maximal domain again give
equality. Each frequency projection commutes with this resolvent and
hence with the semigroup.

For a period $b$ the summands with $\alpha\in(2\pi/b)\Z$ reduce this
operator and its semigroup. To identify the Cartesian domain, the
periodic Stokes operator is self-adjoint by the same weak proof on
one period. In this case the residual has a periodic pressure.
Indeed any mean-zero $L^2$ function on a period cell has a divergence
right inverse vanishing on the whole boundary of the convex cut-open
cell \cite{duran}, hence periodic after identifying the ends.
Duality gives a pressure on the quotient. Test with periodisations of
compactly supported tests to obtain the local equations on the
extension. The same rounded slabs give $H^2$ regularity, here with a
constant that may depend on $b$.
The Fourier inclusion and resolvent proof therefore apply on each
period, including the full zero coefficient.

For an analytic semigroup the growth bound equals the spectral bound
\cite[Corollary IV.3.12(iii)]{engel}. Apply this to the infinite pipe and
the counting-measure sum with exponent $M(R)/2>M(R)$. The larger of
the two constants works in Theorem~\ref{main}.\qed

\clearpage
\section{Verification of the energy margin}\label{energyproof}
For Computation~\ref{energy} take $\nu=1/81$, $n\ge1$ and denote
the spectral variable by $\lambda$. Put $\phi_\pm=u_r\pm\ii u_\tht$, $w=u_z$,
$s=\lambda+\nu l^2$, $\Delta^{(0)}_m=\partial_r^2+r^{-1}\partial_r-m^2/r^2$.
Taking the radial equation plus or minus $\ii$ times the azimuthal
equation of the energy operator yields
\begin{align*}
 \nu \Delta^{(0)}_{n+1}\phi_+-(p'-np/r)+rw&=s\phi_+,\\
 \nu \Delta^{(0)}_{n-1}\phi_--(p'+np/r)+rw&=s\phi_-,\\
 \nu \Delta^{(0)}_n w-\ii lp+r(\phi_++\phi_-)/2&=sw,\\
 (\phi_+'+(n+1)\phi_+/r+\phi_-'-(n-1)\phi_-/r)/2+\ii l w&=0 .
\end{align*}
The four Taylor series for $\phi_+,\phi_-,w,p$ have leading powers
$r^{n+1},r^{n-1},r^n,r^n$, respectively, times series in $r^2$
with coefficients $a_k,b_k,c_k,d_k$. Negative indices mean zero.
There are three free data $a_0,b_0,c_0$. At the first order
\[
 b_1=-(n+1)a_0-\ii lc_0,\qquad
 d_0=2\nu b_1-sb_0/(2n).
\]
For $k\ge1$ define
\begin{align*}
 4\nu k(k+n)c_k&=\ii l d_{k-1}-(a_{k-2}+b_{k-1})/2+s c_{k-1},\\
 R_1&=s a_{k-1}-c_{k-1},\qquad
 R_2=s b_k-c_{k-1}+4\ii\nu l(k+n)c_k .
\end{align*}
Then
\begin{align}
 a_k&=\frac{(k+n)R_1-kR_2}{8\nu k(k+n)(k+n+1)},&
 d_k&=-\frac{(k+n)R_1+kR_2}{4k(k+n)},\label{energyseries}\\
 b_{k+1}&=-\frac{(n+k+1)a_k+\ii l c_k}{k+1} .\notag
\end{align}
Indeed $\Delta^{(0)}_m r^{m+2k}=4k(k+m)r^{m+2k-2}$.
Eliminating $b_{k+1}$ by divergence leaves the two equations
$4\nu k(k+n+1)a_k-2kd_k=R_1$ and
$-4\nu(k+n)(n+k+1)a_k-2(n+k)d_k=R_2$, which give
\eqref{energyseries}.

Let $\mathcal D_E$ be the determinant of the three wall velocities
$(\phi_+,\phi_-,w)$ obtained with the three unit vectors of free data.
The series converge by the bound below. They include all smooth
solutions at the axis. To see this without any analyticity assumption
on the eigenfunction, subtract the series matching its leading data.
Every derivative of the difference vanishes at zero by the recursion.
Adjoin the pressure equation
\[
 (\Delta^{(0)}_n-l^2)p=2w+rw'+\ii lr u_r
\]
from divergence of the symmetric production. The four fields and
their $r\partial_r$ derivatives now satisfy $r q'=B(r)q$ with $B$
bounded up to zero, by the displayed second-order equations. Thus
$\norm{q(r_1)}\le(r_1/r_0)^C\norm{q(r_0)}$ for $0<r_0<r_1$
and a fixed $C$. Letting $r_0$ decrease to zero proves uniqueness.
Conversely the series give smooth Cartesian fields and nonzero data
give nonzero velocity. In particular exclusion of zero from the
determinant rules out an energy eigenvalue.

\subsection{An explicit bound for the omitted coefficients}
For the real interval variable $\xi$ (either $l$ or $\lambda$) carry
the value and derivative of each coefficient. Set
$N(z)=|z|+|\partial_\xi z|$, so $N(zw)\le N(z)N(w)$.
Use bounds $A\ge N(l)$, $S\ge N(s)$ and let $Y_k$ be the maximum of
$N$ on $a_k,b_{k+1},c_k,d_k$. Put
\begin{align*}
 g_c&=\frac{A+1+S}{4\nu k(k+n)},&
 r_2&=S+1+\frac{A(A+1+S)}k,\\
 g_a&=\frac{S+1}{8\nu k(k+n+1)}
       +\frac{r_2}{8\nu(k+n)(k+n+1)},&
 g_p&=\frac{S+1}{4k}+\frac{r_2}{4(k+n)},\\
 g_b&=\frac{(n+k+1)g_a+A g_c}{k+1},&
 \theta_k&=\max(g_a,g_b,g_c,g_p).
\end{align*}
Compute $k=1$ separately by the recursion. For $k\ge2$, with $Z=\max(Y_{k-1},Y_{k-2})$ the first equation bounds $N(c_k)$
by $g_c Z$, then $N(R_1),N(R_2)$ by $(S+1)Z,r_2Z$.
The other three bounds follow on substituting in \eqref{energyseries}.
Each multiplier decreases to zero. Therefore if $K\ge1$ and
$\theta=\theta_{K+1}<1$,
\[
 \sum_{k>K}Y_k\le
 \frac{2\theta}{1-\theta}\max(Y_K,Y_{K-1})
\]
by grouping successive pairs. This also proves convergence with any
fixed geometric weight on the coefficients, by starting sufficiently
far out. It justifies termwise differentiation and gives a tail
allowance for both the wall values and their parameter derivatives.

\subsection{Interval decisions}
The files \code{n1.boxes} through \code{n10.boxes} in \code{certificates/energy/}
specify 125 spectral intervals at $l=0$ and 206 frequency intervals
at $\lambda=\lambda_0$. The checker \code{check_energy.py} there in \code{piece} mode
sets the claim parameters itself, checks the endpoints and coverage
in rational arithmetic, and reevaluates the determinant by the above
series with 128-bit \code{mpmath.iv} intervals. It takes $K\ge4$
and adds the tail to both components of each complex entry before
forming the determinant.
For centre $\xi_0$ and half-width $\delta$ the mean value theorem
on real and imaginary parts gives the enclosure
\[
 \mathcal D_E(\xi_0)+[-\delta,\delta]\,
         \partial_\xi\mathcal D_E([\xi_0-\delta,\xi_0+\delta]).
\]
Either this or direct interval substitution must strictly exclude zero in
some component, with subdivision allowed. The ten \code{check} logs
record $6\,609$ accepted subintervals and no failures. Thus all
the intervals in Computation~\ref{energy} are covered.

\section{Enclosures for the differential equations}\label{arithmetic}
We give the details common to Computations~\ref{zero},
\ref{compacttest}, \ref{start}, \ref{monotone} and \ref{end}.
An interval test here proves an inequality everywhere in a closed
box. Proposed cutting points, bases and approximate inverses can
be chosen by ordinary floating point calculations. They enter the
proof only through the inequalities checked after the choice.

\subsection{Parameter arithmetic}
In \code{replay/model.hpp} a parameter box is mapped affinely to a
cube $[-1,1]^d$, $d\le5$. A complex number depending on the parameters
is enclosed by a polynomial of total degree two and a disc about zero.
The polynomial coefficients are binary64 pairs. Absolute values below
are Euclidean lengths. Let $P,Q$ have sums of lengths of linear
coefficients $p,q$, quadratic coefficients $u,v$, and total coefficient
sums $S_P,S_Q$. In multiplying, the omitted monomials have sum at most
\[
 u(q+v)+pv.
\]
For input radii $r,s$ add $S_Ps+S_Qr+rs$. The affine image of
$[a,b]$ includes a disc of radius $4\eps(|a|+|b|)+10^{-146}$ for
centre and half-width rounding, with $\eps$ as below.

Set $\eps=1.12\cdot10^{-16}>2^{-53}$. There are
at most 21 coefficients and each output coefficient is a sum of at
most four complex products. Each real part or imaginary part of a
product costs two real products and one addition. Bounding the error
along a sum of $j$ operations by $j\eps/(1-j\eps)$ times the sum of
absolute contributions, and counting each monomial pair once, gives
the allowance $48\eps S_PS_Q$, or $12\eps S_PS_Q$ for scalar
multiplication. For addition one can charge
$\eps/(1-\eps)$ times the absolute rounded output in each real
component apart from underflow. A length computed by squaring,
adding and taking a square root needs at most $5\eps$ in relative
error, and the sum of at most 21 lengths needs at most $40\eps$.
The absolute allowance $10^{-146}$ covers underflow, including the
square root of a few units of $2^{-1074}$ lost in a squared length.
Halving and re-expanding the cube adds $10^{-13}$ times the
coefficient sum to the inherited error. Indeed each monomial yields
at most four terms with total weight at most one and each coefficient
sums at most 21 contributions (at most two from any one square).

For nonnegative sums and products the guard $g=1+10^{-12}$ allows
up to $1000$ accumulated rounding factors, since
$(1-\eps)^{-1000}<1+1.2\cdot10^{-13}$. Count these in an expanded
summand, adding counts for a product (twice for a square), taking
the larger count for a sum and charging the new rounding in either
case. This count restarts at each padded bound. For instance a
three-factor matrix product of order at most six adds at most
$2(6+1)$ factors per summand. In the transfer row bounds there are
at most six terms per row, each with at most two geometric factors,
and the residual adds two further geometric quotients. Even allowing
$60$ factors per quotient and $20$ per row sum gives less than $300$.
Subtractions in denominators and the wall weights are treated
separately below. The checks apply to the operands themselves.
For example, each row bound is checked before updating the largest
residual, and each matrix entry before taking a minimum. A non-finite
bound stops the calculation even on a box eligible for subdivision.

Complex reciprocal and square root need only approximate centres.
For a proposed reciprocal $u$ put $H=1-uP$ and verify $|H|\le t<.92$.
Use $u(1+H+H^2)$ with extra radius $|u|t^3/(1-t)$.
For a proposed square root $s$ require $\re s>0$ and a disc about
$s^2$ containing the input and missing the nonpositive real axis.
With $H=(P-s^2)/s^2$, $|H|\le t<.92$, use
$s(1+H/2-H^2/8)$ and radius $|s|t^3/(16(1-t))$ by the binomial
series. These polynomial operations carry their own disc errors.
In the derivative test \code{replay/forms.py} encloses small
non-dyadic constants, including rational quotients and path
directions, with radius $10^{-15}$. The 56 interpolation entries
instead define exact binary64 data.

\subsection{The separate arithmetic for the compact comparison}
\label{compactarith}
The second calculation in \code{compact-plane/bounds.hpp} uses
$U=2.3\cdot10^{-16}>2\cdot2^{-53}$ and pads positive bounds by
multiplying by $1+10^{-12}$ and adding $10^{-140}$. The polynomial
truncation bound is as above. For propagation of input errors and
rounding in products take the larger sums of absolute real and
imaginary components. The product allowance is $24U$ times their
product, or $8U$ for a scalar. Addition uses $U$ times the sum of
absolute output components and the absolute pad.

Here the reciprocal is expanded at $z$ with coefficients $v,-v^2,v^3$,
$v=\bar z/|z|^2$, and the positive square root at $x=\kappa$ with
coefficients $\sqrt x,1/(2\sqrt x),-1/(8x\sqrt x)$.
The checked ranges are $10^{-32}<\operatorname{fl}(|z|^2)<10^{32}$
and $10^{-4}<x<10^6$. With unit roundoff $u_0=2^{-53}$ the squared
norm has relative error at most $3u_0$ in this range, and component
division gives norm error less than $6u_0|v|$. A complex multiplication
costs less than $6u_0$ times the product of norms. The first three
powers thus cost less than $40u_0$ relative error, and the real
square root coefficients less than $10u_0$. The allowance $128U$
on the weighted magnitudes covers both. If $d$ bounds distance
from the centre and $m\le|z|$, the tails are bounded respectively by
\[
 \frac{d^3}{m^3(m-d)}\quad(d<.9m),\qquad
 \frac{\sqrt x(d/x)^3}{16(1-d/x)}\quad(d/x<.9).
\]
Use lower bounds for denominators and pad final bounds.
In series and graph estimates the rows have at most six entries,
with factors $1+10^{-12}$ or $1+10^{-11}$. The geometric denominators
exceed $.019$, so product rounding there costs less than $60u_0$
in the ratio. For three matrix factors even a lost subnormal in the
first product multiplied by an entry of the last factor is covered by
the absolute pad, since finite squared lengths bound such entries by
$2^{513}$. The final comparison on a positive vector includes the
absolute allowance. A control explicitly tests a length $2^{-600}$.

\subsection{Bilinear integrals on the last interval}\label{integrals}
Here are the transfer details for Computation~\ref{zero}. Use state
$(a,p)$ with $p=x\dot a/T$, $T=16$. Rescaling the two initial
derivative columns by positive factors gives $(a,16f,16g,256h)$ and preserves the tests.
On each of 16 equal steps start the two homogeneous transfers from
the identity. For each homogeneous $J$ column $j$ also solve the
$\Omega_{\rm ax}$ system for $(g,q)$ from zero data with $+j$ added to
$\dot q$. For any homogeneous $\Omega_{\rm ax}$ column $(a,p)$,
\[
 (a q-p g)^{\displaystyle\cdot}=a j .
\]
This gives all four integrals without quadrature. If $A_i,B_i,K_i$
denote the two transfers and the integral matrix of successive
steps, their composition is
\[
 A_2A_1,\quad B_2B_1,\quad K_1+A_1^{\mathsf T}K_2B_1 .
\]

For step length $\delta=1/16$ starting at $s_0$ in the scaled
variable of Section~\ref{axis}, write $z=(s_1-s_0)/\delta$,
$x_0=x(s_0)$, $X=\delta y/x_0$. Clearing the denominator gives
\[
 (1+Xz)v'=(M_0+zM_1+z^2 M_2)v,\qquad
 v_{j+1}=\frac{(M_0-jXI)v_j+M_1v_{j-1}+M_2v_{j-2}}{j+1}.
\]
Indeed the momentum coefficient before clearing is
$\delta(y^2/(4Tx)+W+Rz)$ for $\Omega_{\rm ax}$, and the same with $U$
in place of $W+Rz$ for $J$, where
\[
 U=b_1^2/(4T),\quad
 W=U+\ii\lambda^2[w(1-s_0)-\epsilon(1-w)]/(4T),\quad
 R=-\ii\delta\lambda^2 w/(4T).
\]
A bound for the maximum row sum of $\sum|M_i|$ is
\[
 B=\delta\max\left(\frac{T}{x_0},
 \frac{y^2}{4Tx_0}+(1+|X|)(1+\max(|U|,|W|+|R|))\right).
\]
The verifier divides series by $x$ before integrating through degree
$N=24$. With $\rho=|X|+B/(N+1)<1$ the maximum over components of the
absolute tail sum is at most
\[
 \frac{\rho}{1-\rho}\sum_{j=N-2}^N\norm{v_j}_\infty .
\]
Indeed sum the recurrence first to any finite cutoff. Each shifted
component sum is at most this sum of three norms plus the maximum
tail sum to that cutoff. Rearrange and take the limit. The program
requires $\rho<.85$ for the driving and forced columns together.
It allows two octant refinements and further box splits. On the cap
the threshold $.600000000001$ exceeds $3/5$. At $y=b_1=0$,
$w=.5625$, positive sign and $\lambda=56$, the controls reject
raising the required lower threshold to 64 and negating $g$.

\section{Certified continuation of the two planes}\label{series}
After each transfer we change basis and enclose the plane as a graph.

\subsection{Coefficients on a step}
\label{steps}
Let $z$ run from 0 to 1 on one step. In the order of \eqref{state}
write $P=(Y,\Omega,Z_0,D_0,T_0,F_0)^{\mathsf T}$. The ordinary step equation is
\begin{equation}\label{transfer}
 P'=\delta_0 K(z)P,\qquad K(z)=\frac{b_* A}{1-pz}
                      +\frac{B}{1-qz}+D_*+zE_* .
\end{equation}
The matrix $A$ exchanges triples, multiplying the return into the
lower triple by $a_*$. With $X=u\Omega$, $H_*=u(D_0+T_0)+bZ_0$,
\[
 BP=(X,-X,0,-H_*,2H_*,uF_0)^{\mathsf T}.
\]
The polynomial part has zero upper triple and lower triple
\[
 ((\ell+m+m_1z)Y,\quad
   (\ell+m+m_1z)\Omega-(m+m_1z)Y,\quad \ell Z_0+r_b\Omega).
\]
The following substitutions follow by multiplying \eqref{simple}
by the derivative of $x$ divided by $2x$.

\paragraph{Bounded range.}
For $x=x_0+\delta z$ and $N_0=n^2+Lx_0$, use
\begin{align*}
 (\delta_0,b_*,p,q)&=(\delta/2,1/x_0,-\delta/x_0,-L\delta/N_0),\\
 (a_*,\ell,m,m_1)&=(n^2,L,\ii\kappa(1-c-x_0),-\ii\kappa\delta),\\
 (r_b,u,b)&=(r_*,2L/N_0,4\ii\kappa n^2/(r_* N_0)).
\end{align*}
On the initial step $x=\delta z$, put $x_0=0$ in the nonsingular
coefficients, multiply $\ell,m,m_1,r_b,u,b$ by $\delta$ and
take $\delta_0=1$. Omit the $A$ term on the right and replace the
left side by
\begin{equation}\label{initial}
 2P'+(nI-A)P/z .
\end{equation}
This is precisely extraction of the factor $z^{n/2}$.
The initial upper triple is free and the lower one is $n$ times it.

\paragraph{Regular plane at the start of the form test.}
Write $X_0=1+\ii\eta$, $x=t_* X_0(\sigma+\delta z)$,
$\ell=Lt_* X_0\sigma$, $v_*=\sqrt\kappa\,t_* X_0\sigma$,
$V_*=\kappa(1-c)t_*X_0\sigma$, $N_0=n^2+\ell$. With scale
$r_*=\sqrt\kappa$ and $g=\delta/\sigma$ the coefficients are
\begin{align*}
 (\delta_0,b_*,p,q)&=(g/2,1,-g,-g\ell/N_0),\\
 (a_*,m,m_1)&=(n^2,\ii(V_*-v_*^2),-\ii g v_*^2),\\
 (r_b,u,b)&=(v_*,2\ell/N_0,4\ii v_* n^2/N_0).
\end{align*}
At the axis evaluate $\ell,v_*,V_*$ at $\delta$ in place of $\sigma$.
Use \eqref{initial}, $\delta_0=1$, $q=-\ell/n^2$,
$u=2\ell/n^2$, $b=4\ii v_*$, $m=\ii V_*$ and $m_1=-\ii v_*^2$.
Thus only the three face parameters in Computation~\ref{start}
are needed. The coefficients are continuous at $R_s=0$, and so is
the plane, by the locally uniform initial series bound below and
continuous dependence on the remaining steps. The first block ends at $1/256$ of the distance and
eight doublings reach the section, each with four equal steps except
the last two, which use eight each.

\paragraph{Wall plane at the match.}
Use $x=1-yd(\sigma+\delta z)$ from the wall inwards, $y=y_e$,
$r_*=1/\chi^2$, and multiply the lower triple in \eqref{state}
by $\chi$. For $x_0=1-yd\sigma$, $H_0=1-yd\sigma(1-s_0)$ take
\begin{align*}
 (\delta_0,b_*,p,q)&=(-\lambda d\delta/2,1/x_0,yd\delta/x_0,
                                    yd\delta(1-s_0)/H_0),\\
 (a_*,\ell,r_b)&=(s_0(\xi/\lambda)^2,(1-s_0)(\xi/\lambda)^2,1),\\
 (u,b)&=(2\chi(1-s_0)/H_0,4\ii\chi w s_0/(\lambda H_0)),\\
 (m,m_1)&=(\ii(wd\sigma-\operatorname{sgn}(c)(1-w)),\ii wd\delta).
\end{align*}
In fact $\chi^2\kappa=1/a$ and the multiplier from $\chi\theta$ to
step differentiation is $-\lambda d\delta/(2x)$.
These entries stay bounded as $y$ decreases to zero. Start with the
three coordinate vectors for $\Omega,D_0,T_0$ and take 64 equal steps.

\subsection{Series remainder}
For a column of power series use the complete sequence space with norm
\[
 \norm P_w=\max_i\frac{\sum_{j\ge0}|P_{j,i}|}{w_i},\qquad w_i>0 .
\]
At the axis the lower weights are $n$ times the upper weights.
Suppose $|p|\le p_0<1$, $|q|\le q_0<1$. A bound $\rho$ for
multiplication by $\delta_0 K$ is the weighted maximum row sum of
\[
 |\delta_0|\left(\frac{|b_*|\,|A|}{1-p_0}+
        \frac{|B|}{1-q_0}+|D_*|+|E_*|\right),
\]
omitting the first term at the axis. Here and below matrix absolute
values are entrywise. Each row weights entry $(i,l)$ by $w_l/w_i$.
This estimate follows by summing absolute convolutions in each
component before taking the maximum.

For ordinary steps the inverse of differentiation into degree $j$
divides by $j$. For \eqref{initial} the corresponding matrix is
\[
 ((n+2j)I-A)^{-1}=\frac{(n+2j)I+A}{(n+2j)^2-n^2}.
\]
It is entrywise nonnegative and decreasing in $j$, with weighted row
sums $1/(2j)$ because the lower weights are $n$ times the upper ones. On forcing starting at degree $N$ the inverse therefore
has norm at most $1/(\gamma_*(N+1))$, where $\gamma_*=2$ at the
axis and 1 elsewhere. Entrywise domination by the first inverse
matrix justifies this estimate for sums over degrees.

Let $P$ now be the polynomial obtained through degree $N$ by applying
these inverses to the successive coefficients of $\delta_0 KP$.
Set
\[
 R=[z^N]KP,\quad U=b_*A[z^N]\frac{P}{1-pz},\qquad
 V=B[z^N]\frac{P}{1-qz}
\]
with $U=0$ at the axis. After the first residual coefficient $R$,
the coefficients of $KP$ in degrees $N+j$, $j\ge1$, are
$p^j U+q^j V+\ind{j=1}E_*P_N$.
If $\rho<\gamma_*(N+1)$, inversion on the unknown tail is a
contraction. The correction has norm at most
\begin{equation}\label{remainder}
 \frac{|\delta_0|}{\gamma_*(N+1)-\rho}
 \max_i\frac{|R_i|+p_0|U_i|/(1-p_0)+q_0|V_i|/(1-q_0)
                         +|(E_*P_N)_i|}{w_i}.
\end{equation}
This proves convergence inside the unit disc and absolute convergence
at the endpoint. Uniqueness identifies the value there with the exact
transfer. In particular a sufficiently short initial step proves the
regular series assertion of Section~\ref{planes}.
The code \code{replay/propagate.hpp} requires pole ratios below $.95$ (denominators above $.05$)
and a gap greater than $.2$, using degrees 17 at the starting section,
16 at the wall and 19 for the direct comparison. The upper bound on
the subtrahend in the gap is inflated. Close subtraction is exact by
Sterbenz's lemma, and otherwise a single rounding suffices.

\subsection{The second compact recursion}
The degree-21 verifier uses a different recurrence.
On an ordinary step set $h_1=\delta/x_0$, $g=Lx_0/N_0$ and generate
the coefficients of
\[
 V=P/(1+h_1 z),\quad T=P/(1+h_1g z),\quad Q=(1+h_1z)P .
\]
At the first step use $x_0$ equal to its endpoint, $N_0=n^2$,
$h_1=1$, $V=0$, $Q=zP$. Put
\[
 \ell=Lx_0,\quad m=\ii\kappa(1-c)x_0,\quad r_1=\sqrt\kappa\,x_0,\quad
 c_1=-\ii\kappa x_0^2,\quad u=2g,\quad b=4\ii r_1 n^2/N_0.
\]
The right side before the multiplier is $AV+D P+C Q+B T$.
Here $B$ is as in \eqref{transfer}. The lower triples of $DP,CP$ are
\[
 ((\ell+m)Y,(\ell+m)\Omega-mY,\ell Z_0+r_1\Omega),\qquad
 c_1(Y,\Omega-Y,0)
\]
and their upper triples vanish. Multiply by $h_1/2$ off the axis,
and use \eqref{initial} at the axis. These formulae follow by writing
$x=x_0(1+h_1z)$ or $x=x_0z$, respectively.

With $H\ge|h_1|$, $q_0\ge|h_1g|$, require $H<.5$ off the axis,
$q_0<.98$, and put $e=1+H$ or 1 at the axis. The row bound before
the multiplier uses
\[
 |A|/(1-H)+|D|+e|C|+|B|/(1-q_0)
\]
without the first term at the axis. After degree $N$ the additional
residual beyond its first coefficient is bounded componentwise by
\[
 H|A V_N|/(1-H)+q_0|B T_N|/(1-q_0)+H|C P_N|
\]
with the same omission. This is \eqref{remainder} in relative step
coordinates. Both gaps after applying the step multiplier must
exceed $.25$. All step endpoints in the path parameter are dyadic.
Ten doublings from the first block and a uniform subdivision on the
wall side reach the common endpoint.

\subsection{Changes of frame and sign tests}\label{graphs}
Work in a frame $U$ proposed by numerical orthogonalisation.
If $\norm{U^*U-I}_\infty\le\delta<1$ in maximum row sum,
$U^{-1}=(U^*U)^{-1}U^*$. Thus in applying $U^{-1}$ to columns
we can use $U^*$ and charge $\delta/(1-\delta)$ times the maximum
entry modulus of the resulting product. This gives an enclosure
for the transferred old frame in the new one. The test in \code{replay/plane.hpp} requires $\delta<10^{-7}$. Partition that matrix as
$\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$.
An incoming graph has lower triple $(G+\Delta)$ times its upper
triple, with $|\Delta|\le E$ entrywise. For a proposed right inverse
$J$ define
\[
 H=(C+DG)J,\quad K=I-(A+BG)J.
\]
Propose $F$ by two substitutions in $F=H+FK$. Its radius may
be reset to zero since we recompute the entire residual and bound
\begin{equation}\label{graph}
 R=|H-F+FK|+|D-FB|E|J|,\qquad Q=|K|+|B|E|J|.
\end{equation}
The test in \code{replay/plane.hpp} requires a positive matrix $L$
with $L>R+LQ$ entrywise. Each row of $L$ gives a contracting weight
for right multiplication by $Q$. Thus the true denominator times $J$
is invertible by a Neumann series. Subtracting $F$ from the true
graph gives an error satisfying $|\Delta_{\rm new}|\le R+
|\Delta_{\rm new}|Q$, hence $|\Delta_{\rm new}|\le L$ by iteration.

The real matrix products forming $R,Q$ and the last right side use
only relative padding. The additive norm terms in $R,Q$ are at
least $10^{-146}$, leaving slack above $10^{-159}$ after the
rounding count in Section~\ref{arithmetic}. The checked squared lengths bound the entries of $J$ by $2^{513}$.
Even a loss of $2^{-1074}$ before multiplication by such an entry
costs less than $10^{-168}$ per term, absorbed by this slack.

The second compact test requires $q=\norm Q_\infty<.95$.
It starts every error entry at $\norm R_\infty/(1-q)$, which bounds
$R(I-Q)^{-1}$, then makes eight replacements by upper bounds on
$R+EQ$. Each replacement preserves enclosure.

At the section in Computation~\ref{start}, substitute the columns of
the enclosed plane into the form with $D_f=8m_0$. For example the
coefficient of $W/h$ in $R_b W$ is
$4\ii(\sqrt\kappa\,t_*)(1+\ii\eta)\gamma/\MM$ at the section.
All powers of $\kappa$ thus occur in the three bounded parameters
already given. A numerical Cholesky factor proposes a congruence on
the three by three Gram matrix. Strict positive diagonal dominance
after the enclosed congruence proves positivity and at the same time
shows that the congruence matrix has full rank.

More generally, for Hermitian $H$ let $d_i$ bound the diagonals
below and $r_{ij}$ the off-diagonal moduli above. The check
\begin{equation}\label{comparison}
 x_i>0,\qquad d_i x_i>\sum_{j\ne i} r_{ij} x_j
\end{equation}
proves positivity by diagonal congruence with $x$. We use this also
for the negative of a wall Gram matrix and for the derivative of
the form. In the latter test the program may first subtract multiples
of one row from others and the conjugate multiples of the corresponding
column from the other columns. These unit triangular congruences are
invertible regardless of the accuracy of the proposed multiples.
All their operations are enclosed. Iteration to find $x$ is only
a way of proposing a vector for \eqref{comparison}.

In \code{real_lower()} the
constant real part minus a padded upper bound on the variation is
rounded to nearest. The result need not be a lower endpoint.
For the axisymmetric and regular-plane tests the comparison is
strict against a representable upper bound. By monotonicity of
rounding the exact difference then exceeds that bound too. In the
derivative test a positive difference is divided by the guard
before weighting. In the wall test the opposite side is multiplied
by the guard and padded absolutely. This pays for both the rounded
difference and the multiplication by the positive weight as well
as the two-term sum. Close subtraction is exact by Sterbenz's lemma,
and the absolute pad covers subnormal losses in the comparison.

\section{The differentiated form on bounded boxes}\label{charts}
Differentiate the form along the differential equation first.
Apply the balancing congruence pointwise, so its factors are not
differentiated.

\subsection{Generator identities}
Throughout this section a dot denotes $\theta$. Write $j=\dot{\MM}/\MM$.
The needed coefficient derivatives are
\begin{align*}
 \dot m_c&=2m_c-2\ii\kappa x^2,&
 \dot N&=\alpha_0 N,&
 \dot\rho&=\dot m_c/\MM-\rho j,\\
 \dot R_b&=R_b(2-\alpha_0-j),&
 \dot S&=-\dot R_b(2-\rho)+R_b\dot\rho,&
 \dot C&=C(2-j).
\end{align*}
Define
\begin{align*}
 P&=\beta-xR_b,& Q&=-\beta-xS,&
 D_{\rm row}&=-2\alpha_0R_b-\dot R_b,& E&=2\alpha_0R_b-\dot S,\\
 l_0&=2-j,& l_1&=l_0\rho+\dot\rho,&
 d_0&=l_0+\alpha_0,&d_1&=l_1+\alpha_0(2-\rho).
\end{align*}
Also put
\[
 H_1=N+xS+C[N(S+\rho R_b)-(Q+\rho P)S],\qquad
 H_2=\alpha_0-C(E+\rho D_{\rm row}).
\]
Substituting \eqref{six} yields
\begin{align}
 \dot A&=A_1-\dot R_bW,\qquad \dot B=B_1-\dot S W,\notag\\
 \dot A_1&=\MM A-\alpha_0 A_1+PB+(PS-NR_b)W+D_{\rm row}\theta W,\notag\\
 \dot B_1&=\MM B-m_c A+2\alpha_0 A_1+\alpha_0 B_1
               +QB+(QS-NS)W+E\theta W,\notag\\
 \dot Z&=T+C(\dot S+\rho\dot R_b)W-C(l_0B+l_1 A),\label{rows}\\
 \dot T&=H_1W+H_2\theta W-C(Q+\rho P)B-C(d_0B_1+d_1 A_1).\notag
\end{align}
For example the coefficient of $W$ of order $\MM$ in $\dot B_1$
cancels by $\MM S-m_cR_b+2b_c=0$. In $\dot T$ the leading fast
terms cancel by $C\MM=x$ and $\MM\rho=m_c$.
In $\dot A_1$ we used $\MM R_b=b_c$.

Let $g=D_f$, $u=1/D_s$ and use the unmixed vector
\[
 (f_0/g,g_1/g,f_2/g,g_3/g,z,U),\qquad
 z=Z/h,\quad U=uT/h .
\]
For a column let $Y_0,q$ be the half sums of the two fast pairs,
$Y_p,q_p$ their half differences. Thus
$A=gY_0$, $B=gq$, $A_1=g\sqrt{\MM}Y_p$,
$B_1=g\sqrt{\MM}q_p$. Put
\begin{equation}\label{inversecol}
 W_0=W/h=z+(gC/h)(q+\rho Y_0),\quad
 V_0=u\theta W/h=U+(ugC\sqrt{\MM}/h)(q_p+\rho Y_p).
\end{equation}
The six rows in half sums and differences before
the derivatives of $1/g$ and $u$ are
\begin{align*}
 &\sqrt{\MM}Y_p-(h/g)\dot R_b W_0,\qquad
 \sqrt{\MM}q_p-(h/g)\dot S W_0,\\
 &\sqrt{\MM}Y_0-(\alpha_0+j/2)Y_p+
       [Pq+(h/g)((PS-NR_b)W_0+D_{\rm row} V_0/u)]/\sqrt{\MM},\\
 &\sqrt{\MM}q+2\alpha_0Y_p+(\alpha_0-j/2)q_p\\
 &\hspace{25mm}+[-m_cY_0+Qq+(h/g)((QS-NS)W_0+E V_0/u)]/\sqrt{\MM},\\
 &U/u+C(\dot S+\rho\dot R_b)W_0-(gC/h)(l_0 q+l_1Y_0),\\
 &uH_1W_0+H_2V_0-(ugC/h)[(Q+\rho P)q+\sqrt{\MM}(d_0q_p+d_1Y_p)] .
\end{align*}
Indeed $\theta(A_1/\sqrt{\MM})=(\dot A_1-jA_1/2)/\sqrt{\MM}$,
and similarly for $B_1$. Take sums and differences of the first and
third, and second and fourth, rows. Include the logarithmic derivative
of $1/g$ on each fast diagonal and of $u$ on the last diagonal,
converting all rows to the time derivative specified below. This
defines the generator $K$ in the unmixed coordinates.

Let $P_0$ be the matrix of the form in these coordinates.
The prime and $K$ use the same derivative, $(t/m_0)\dd/\dd t$ on
the first segment and $\dd/\dd t$ on the second. For a positive
diagonal matrix $D_{\rm bal}$ the test is
\begin{equation}\label{matrix}
 D_{\rm bal}^*(P_0'+P_0K+K^*P_0)D_{\rm bal}>0 .
\end{equation}
The fast block splits on the pairs $(0,3)$ and $(1,2)$, numbered
from zero. With $b=-\rho/4$, $A_f=100$, $D_-=-100(1+9f)$ the blocks are
\[
 \begin{pmatrix}16A_f+D_-|b|^2&D_-\bar b\\D_-b&D_-\end{pmatrix},
 \qquad
 \begin{pmatrix}A_f&A_f b\\ A_f\bar b&16D_-+A_f|b|^2\end{pmatrix}.
\]
Thus the differentiated fast block after congruence uses the
product rule with $h_f b'$ and $-900 h_f f'$ for the two differentiated
quantities, $h_f$ the square of the common fast congruence entry.

\subsection{First segment}
Use prime $(t/m_0)\dd/\dd t=(u/2)\theta$, a positive multiple of
the required derivative. Let $e>0$ be the scale chosen separately in each range. Put $X=1+\ii\eta$, $s=n^2u^2$,
\[
 \delta=\sqrt\kappa\,tu,\qquad D_{\rm phase}=\kappa t(1-c-t)u^2,
 \qquad p=e\delta,\qquad B_0=e^2D_{\rm phase},
\]
\[
 \mu=eu\sqrt{\MM},\qquad
 \mu^2=e^2H_0+\ii X(B_0-\ii\eta p^2).
\]
Take $D_{\rm bal}=\diag(\sqrt e I_4,I_2)$. Then
$\sqrt{\MM}=\mu/(ue)$, $h=tue/p$, and
\[
 gC/h=8peX/\mu^2,\qquad ugC\sqrt{\MM}/h=8pX/\mu .
\]
For the other factors in \eqref{rows} use $(t/p)$ times
$(R_b,S,\dot R_b,\dot S)$ and $(PS,QS,D_{\rm row},E)$.

These expressions extend without dividing by $p$ after substitution.
For instance $(t/p)R_b=4\ii p X\gamma/\mu^2$,
$(t/p)PS=\beta(t/p)S-X((t/p)R_b)tS$.
The remaining slow entries use $u^2H_1,H_2$.
The logarithmic derivatives of $u$ and $1/g$ are
$-u(1-s)/2$. Also
\[
 H_0'/H_0=u(\alpha_0-2(1-s))/2,\qquad f'=u(1-s)f
\]
below saturation, and $f'=0$ above it. In \eqref{firstform} the
imaginary multiplier of $1/H_0$ before the factor $1.3$ is
$\tau(u^2-1/49)$ below saturation and zero above. These formulae
give the entire slow derivative by the product rule.

For $m_0\ge7$ take $e=1/\max(1,\delta,\sqrt{|D_{\rm phase}|})$.
Then $0<u\le1/7<.143$, $0\le s\le1$ and one of
$e,p,|B_0|$ equals one. The four boxes have the following free
parameters in addition to $u,s$, with unsigned variables in $[0,1]$.
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Fixed&Free\\\midrule
$e=1$&$p$, $-1\le B_0\le1$\\
$p=1$&$\sqrt e$, $-1\le B_0\le1$\\
$B_0=\pm1$&$\sqrt e$, $p$\\\bottomrule
\end{tabular}
\end{center}
Below $m_0=7$ we need only cover $v_a\ge28$. Take $e=m_0/v_a$
and use $u\in[1/7,1/n]$, $\sqrt{28/v_a}\in[0,1]$.
Then $p=\sqrt\kappa\,t/v_a$ and
$B_0=\kappa t(1-c)/v_a^2-p^2$. Either $p=1$ with
$-2\le B_0\le0$, or $B_0=\pm1-p^2$ with $0\le p\le1$.
There are three boxes for each $1\le n\le6$ and three more at the
smaller join, where $n=1$ and $u\ge2/\sqrt7>.7559$. This gives
$4+3\cdot7=25$ first-segment boxes. In \code{chartlist()} in
\code{replay/derivative.cpp}, \code{H,K,B} fix $e=1,p=1,|B_0|=1$
respectively. Loop index 7 in the low orders denotes the smaller
path at $n=1$ (part \code{d}).

\subsection{Second segment}
Use prime $\dd/\dd t=\varphi\theta$ on the state, $\varphi=d/(2x)$.
A segment of positive length has $0<v\le h_0=1/128$ throughout
the comparison. Put $\mu=yv\sqrt{\MM}$ and
\[
 w=y/a,\quad \xi=ky,\quad u=1/k,\quad p=\xi v,\quad
 \mu^2=(yv)^2\MM=p^2H+\ii x\big(wd-\operatorname{sgn}(c)(1-w)\big).
\]
Then $h=yv\sqrt a$. With $j_1=J/\sqrt a$, $a_1=x/\mu^2$,
$a_2=x/\mu$, the two increments in \eqref{inversecol} are
\[
 W_f=W_0-z=pj_1a_1(q+\rho Y_0),\qquad
 U_f=V_0-U=j_1a_2(q_p+\rho Y_p).
\]
Use fast congruence $\sqrt{yv}$ and the finite combinations
\[
 yR_b,\ yS,\ y^2\dot R_b,\ y^2\dot S,\quad
 y^2(PS,QS,D_{\rm row},E),\quad y(l_0,l_1,d_0,d_1).
\]
For example $yR_b=4\ii w x\gamma/\mu^2$.
The logarithmic derivative of the fast normalisation, after its
diagonal congruence, is $-yv J'/J$. For the slow rows set
\[
 Z_{\rm row}=C(\dot S+\rho\dot R_b),\quad
 L_b=H[1+C(S+\rho R_b)],\qquad L_1=y[xS-C(Q+\rho P)S].
\]
Then $yuH_1=\xi L_b+uL_1$ and before the factor $\varphi$ the rows
take the form
\begin{align*}
 \theta z&=Z_{\rm row}z+kU+Z_F,\\
 y\theta U&=(\xi L_b+uL_1)z+yH_2U+U_F,\\
 Z_F&=Z_{\rm row}W_f-kv j_1a_1 y(l_0q+l_1Y_0),\\
 U_F&=(\xi L_b+uL_1)W_f+yH_2U_f
       -yv j_1a_1 y(Q+\rho P)q-j_1a_2 y(d_0q_p+d_1Y_p).
\end{align*}
In these expressions the slow rows of $P_0K$ can be formed directly.
For example if the slow triple is $(P_s,O,U_s)$ and slow congruence
entries are $y,K_u$, its two fast-column contributions are
\[
 \varphi\sqrt{yv}\,[yP_s Z_F+O U_F],\qquad
 \varphi K_u\sqrt{v/y}\,[\bar O y Z_F+U_s U_F].
\]
This keeps $yP_s$ bounded at small $y$.

For differentiating \eqref{secondform} put $g_0=-(1-s_0)d/H$,
$R_0=H^{-1/2}$, $B=u^2/(\sqrt G H)$. Then
\[
 R_0'=g_0R_0/2,\quad B'=B(g_0-(1-s_0)/(2G)),\quad
 v'=(1+w/2)v/y .
\]
Below saturation $f'=k^2(1-s_0)/49$, otherwise $f'=0$.
Thus $o'=1.3[R_0'+3.3\ii(y(1-f)B'-(1-f+yf')B)]$.
For the last diagonal differentiate
$-.75 f(.35+1.3y)|R_0|^2$ and add $.75v'$.
The first diagonal contributes $-.75f'+6.5u^2/y^2$ before the
$k\ge100$ correction. For \eqref{smallform} use
$y B_c'=-2B_c(1-B_c)$ and $z_1'=1/y_0$ in the Bernstein products.
The derivatives of the three entries are
$(F+yF')/y^2,O',E'+.75v'$, with
$(yuC_3)'=u(yC_3'-C_3)$.
In \code{contour/low/metric.hpp}, \code{dF,dO} include a factor
$y$ in the time derivatives, whereas the last diagonal derivative
includes $-.015/(5/8)=-.024$.

\subsection{The 58 boxes on the second segment}
For $k\le100$ there are eight choices of frequency range.
One is the smaller join $1\le k\le\sqrt3$, $n=1$.
For $k^2G\le49$ at the ordinary join use $n=1,\ldots,6$ and
\[
 \max(n,\sqrt3)\le k\le\sqrt{98-n^2},\qquad
 k^2\le n^2+(49-n^2)/(1-y).
\]
These follow from $k^2G=n^2+(1-y)(k^2-n^2)$.
For $k^2G\ge49$ take $7\le k\le100$ with free $s_0\in[0,1]$.
This includes $n=7,L=0$ with $f'=0$. At a crossing use the branch on each side.
In each range use both signs, $0\le w\le1$, and the following three
parameterisations. The columns $B,C$ give the two varying inputs,
in $[0,1]$ except that $y\le y_0$ in the first row. The last two
columns specify the slow congruence $\diag(y,K_u)$ and the factor
used in its products.
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Range&$B$&$C$&$K_u$&$K_u\sqrt{v/y}$\\\midrule
$\xi\ge h_0$&$y$&$\sqrt{v/h_0}$&$\sqrt u$&$C\sqrt{h_0/\xi}$\\
$v\le\xi\le h_0$&$\xi/h_0$&$\sqrt{v/\xi}$&$\sqrt u$&$C$\\
$\xi\le v$&$v/h_0$&$\sqrt{\xi/v}$&$C\sqrt u$&1\\\bottomrule
\end{tabular}
\end{center}
These are rows \code{F,R,Z}. The ordinary ranges give
$7\cdot2\cdot3=42$ boxes and the smaller range gives six.
On \code{F} intersect with $ky\ge h_0$ and $w\ge y/(y+3)$.
For fixed ordinary orders use the upper endpoint for $y$ in the
upper bound on $k^2$ above ($h_0/k_-$ suffices on the last two
rows, with $k_-$ the lower bound for $k$). Enlarge all endpoints
outwards, using $1.73205<\sqrt3<1.732051$.

For $k\ge100$ we have $f=1$. Set
\[
 D_u=\max(\xi,v),\qquad D_z=\max(D_u,u/\xi),\qquad
 a_i=\sqrt{\xi/D_i},\quad c_i=\sqrt{v/D_i},\quad
 b_z=\sqrt{u/(\xi D_z)} .
\]
Use slow congruence entries $\sqrt{y/D_z},\sqrt{y/D_u}$.
All $a_i,c_i,b_z$ lie in $[0,1]$. Products can be evaluated using
$\xi c_i=\sqrt p\,a_i$, $y/D_i=u a_i^2$ and
$u^2/(yD_z)=b_z^2$. For instance the derivative of the correction
in \eqref{secondform} after congruence is
\[
 -8(1/128-v)u a_z^2+4(1-2y)(1+w/2)c_z^2 .
\]
The five rows below for each speed sign finish the cover.
\begin{center}
\begin{tabular}{@{}llll@{}}\toprule
Range&$A$&$B$&$C$\\\midrule
$\xi\ge1$&$y$&$1/\xi$&$\sqrt p$\\
$\xi\le1,\ D_u=D_z=\xi$&$\sqrt\xi$&$b_z$&$c_u$\\
$\xi\le1,\ D_u=\xi,\ D_z=u/\xi$&$\sqrt u$&$a_z$&$c_u$\\
$D_u=D_z=v$&$v$&$b_z$&$a_u$\\
$D_u=v,\ D_z=u/\xi$&$v$&$c_z$&$a_u$\\\bottomrule
\end{tabular}
\end{center}
The rows \code{X,T,R,Z,Q} split at $\xi=1$, then according to
the maxima $D_u,D_z$. Retain $u\le.01$, $v\le h_0$. The ten boxes
include $k=100$, where the corrected formula applies.
In the first row $u=AB\le.01$, $v=BC^2\le h_0$ and
$p^3=k^3vw/\kappa$, so $\sqrt p\le\sqrt{1.89/128^{1/3}}<.62$.
In rows two and three $\xi=A^2,AB$, respectively, $v=\xi C^2$,
and $\sqrt u=B\xi$ in row two. In the last two rows $\xi=AC^2$.
In row four $\sqrt u=ACB$. In row five $a_z=BC$ and $\sqrt u$
may be kept independent in $[0,.1]$. Together with $0\le w\le1$,
$y\le y_0$ and the unit intervals for the ratios these bounds cover
every physical point. At added boundary points only the finite
expressions are tested. Every physical congruence has positive entries.

\subsection{Checks on the matrices}
The exact check \code{contour/identities.py} compares transformed
generator rows after the cancellations in \eqref{rows}. It treats
scalar coefficients and specified derivatives as indeterminates, uses
$\MM=(\sqrt{\MM})^2$, $m_c=\rho\MM$ and $N=H/u^2$ ($H_0/u^2$ on
the first segment), and compares Laurent polynomials. It uses the
row expressions in \code{outer/axis.hpp}, \code{core/core.hpp},
\code{joint/ray.hpp}, \code{joint/wide.hpp} and \code{low/make.py}
under \code{contour/}. A formal fast column has four independent
entries. The second-segment comparisons include multiplication of
the slow rows by a formal Hermitian block. There are 12 identities
for each first-segment implementation and 18 for each second-segment
implementation. Three controls reverse the sign of the $-R_b H_0$
term on the first segment, insert a factor $y$ and substitute
$a_z$ for $b_z$. See \code{contour/identities.log}. The derivation
from \eqref{six}, substitutions for parameters and scales, derivatives
of weights and of the mixed fast block, and coverage are hand
calculations. The 78 identities do not test the full derivative.

The interval test uses the constants of Section~\ref{arithmetic}.
Subdivisions share endpoints. Besides the range constraints above,
the program uses $|c|=y(1-w)/w\le3$, taking 3 as the upper bound
when the lower $w$ is zero. The ratio $(y+|c|)/(y_0+|c|)$ increases
in both arguments. Endpoint bounds are enlarged outwards by the
positive arithmetic allowance of Section~\ref{arithmetic}.
For a real nonnegative square root one may always enclose its range
by endpoint bounds. The test applies
\eqref{comparison} to \eqref{matrix}, first directly and then if
needed after the invertible shears of Section~\ref{graphs}. Its two
controls reverse a fast sign and the slow cross term.
The returns from \code{replay/derivative.log} are as follows.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Portion&Initial boxes&Positive&Excluded\\\midrule
First, $m_0\ge7$&4&812&0\\
First, $m_0\le7$, ordinary join&18&1154&0\\
First, $m_0\le7$, smaller join&3&191&0\\
Second, ordinary join to $k=100$&42&37139&230\\
Second, smaller join&6&18916&12\\
Second, $k\ge100$&10&2407&214\\\midrule
Total&83&60619&456\\\bottomrule
\end{tabular}
\end{center}
This proves Computation~\ref{monotone}.

\section{The wall test at the moving match}\label{wall}
To avoid division by small $y$ or $1/k$, restrict each box and
bound the form from above before restricting it to the wall plane.

\subsection{Restrictions on the boxes}
In the boxes of Section~\ref{separate} impose
\begin{align*}
 w&\ge y/(3+y),& w&\ge10000y^3/\lambda^2,&
 y&\le(\lambda^2 w/10000)^{1/3},\\
 \lambda&\ge100y\sqrt{y/w},& \xi&\le1.89(\lambda^2w)^{1/3}.
\end{align*}
These follow from $|c|\le3$, $\kappa y^3=\lambda^2w$,
$\kappa\ge10000$ and the bound on $k$. On the ordinary join also
use $\xi\ge\max(n,\sqrt3)y$ and $s_0\ge y^2/\xi^2$, taking $n=1$
in the lower bound if the order is free. Only positive $w,y,\xi$
are required. All restrictions use outward endpoints, with cube
roots checked by cubing. Empty intersections may be discarded.
Each digit of a subdivision tree selects a coordinate for bisection.
The two children share an endpoint. Both terminal symbols require
the same test, and any further subdivision covers the restricted box.

Write subscripts $-,+$ for bounds, taking $c_-,c_+$ to bound $|c|$
here. Use $|c|=y(1-w)/w$, with upper bound 3 when $w_-=0$.
On the smaller path take $k_\pm$ directly from the interval for $k$.
On the ordinary path put $k_-=\max(\sqrt3,\xi_-/y_+)$ and
$k_+=\xi_+/y_-$. On both paths set $f_\pm=\min(1,G_\pm k_\pm^2/49)$.
If $y_-=0$, read $k_+=\infty$. In this case the program uses
$10^{20}$ in three comparisons. This gives $f_+=1$ since $G_+\ge1/2$,
and hence a zero lower bound on the rotation in \eqref{secondform}.
The remaining comparison $k_->k_+$ cannot reject a box. Indeed the
tree depth is at most 38 and at most 14 further bisections are allowed.
After $j$ bisections on a ray, $w_+,\xi_+\ge2^{-j}$ and
$y_+\ge2^{-j-2}$. Initially these hold, and bisection costs at most
a factor two. The upper restrictions preserve the bounds since at
$\lambda=128$ both cube root bounds are at least $w_+$ and
$\xi_+/\sqrt3\ge\xi_+/2$. Thus $k_-<50\cdot2^{54}<10^{20}$
even with rounding.

\subsection{An upper form}
After the wall transfer in Section~\ref{series}, use
$\chi^2\MM,\chi^2m_c,\chi^2(R_b,S)$ with $W/\chi^2$ and the
scaled derivatives. In the slow coordinates put
\[
 z_{\rm w}=Z/(\lambda\chi^2),\qquad U_{\rm w}=T/\chi .
\]
Then $Z/h=yz_{\rm w}/\sqrt a$ and $T/(kh)=U_{\rm w}/(k\sqrt a)$. Multiplication
of $\mathcal Q$ by $k^2a$ changes the slow triple to
$(\xi^2p,\xi o,q)$ and the common fast coefficient to
$100a_0/(G b(y))$, where $b(y)=(.4+7.6(y/y_0)^{3/2})^2$.
Thus put
\[
 C_-=\frac{100(y_0+c_-)}{G_+b(y_+)},\qquad
 C_+=\frac{100(y_0+c_+)}{G_-b(y_-)} .
\]
Use $C_+$ on the positive fast pair and $-(1+9f_-)C_-$ on the
negative pair, retaining the factors 16 and 1.

For both joins bound the last correction $.75(v-v_J)$ above by
\[
 \frac{.75}{\lambda_-}
 \left(1-\frac{y_-}{y_0}\sqrt{\frac{y_-+c_-}{y_0+c_-}}\right)
\]
since the subtracted quantity increases with $y$ and $|c|$.
On the ordinary join bound the rest of the $U_{\rm w}$ diagonal by
$-.75 f_-(.35+1.3y_-)/|H|_+$. The extra term for $k\ge100$
vanishes. The $z_{\rm w}$ diagonal is at most $-.75 f_-\xi_-^2$ plus
an upper bound on $6.5y(1-2y)$. For $\xi_+<2$ use
$6.5(1-2y_-)\xi/k_-$, retaining $\xi$ as a variable.
Otherwise use $6.5\min(1/8,y_+(1-2y_-))$. Enclose the complex
off-diagonal using both endpoints of $3.3y(1-f)/(k^2\sqrt G)$.
On the smaller join use $k\xi F,\xi O,E$ before the common
correction, since $\xi^2/y=k\xi$. The argument $B_c$ is
$w^2/(w^2+(1-w)^2)$, regular at both ends.

For rounding, $1-w_\pm$, $1-f_\pm$ and (on the ordinary path)
$1-2y_-$ are exact by Sterbenz when the subtrahend is at least
$1/2$. Otherwise there is no severe cancellation. Inflate the
positive coefficient and reduce the magnitude of the negative one
by the guard. In the last correction divide the subtracted product
by the guard before subtracting from one, then inflate the result.
For an interval $[l,h]$ the extra $10^{-14}(|l|+|h|)$ in
\code{region} covers midpoint rounding even for a narrow interval.

These substitutions only increase the diagonal entries at each
physical point. The graph test of Section~\ref{graphs} represents
$(f_0,f_1,z_{\rm w})$ over $(f_2,f_3,U_{\rm w})$. Denote its rows by $R_1,R_2,R_3$,
put $e=(0,0,1)$ and write the resulting slow triple as $(z_0,o_0,u_0)$.
The upper form on the graph has matrix
\begin{align*}
 &-(1+9f_-)C_-\diag(16,1,0)+C_+(16R_1^*R_1+R_2^*R_2)\\
 &\hspace{18mm}{}+z_0R_3^*R_3+o_0R_3^*e+\bar o_0e^*R_3+u_0e^*e .
\end{align*}
The program \code{replay/wall.cpp} applies \eqref{comparison} to
its negative. Restriction preserves the ordering of Hermitian forms,
so the strict sign proves the assertion on the wall plane.
Both controls use the same ordinary positive ray point on every
root, setting $C_-=-C_+$ or the last slow diagonal to $10000$.

\section{Formal verification}\label{formal}
The Lean 4 theorem \code{Pipeflow.linearStability} in \code{Main.lean}
has conclusion \code{Pipeflow.LinearStability}. It takes 22 analytic hypotheses
formulated from the cited results and six mathematical consequences
of seven computer-assisted tests. The deductions from the cited
formulations and the finite records to these hypotheses are external
to Lean.

For each $R>0$ the conclusion asserts that every modal set of real
parts has a greatest element $m$, that $M$ is the least upper bound
of these maxima and that $M<0$. It then gives one $C\ge1$ for the
line and every positive period, existence and uniqueness for every
datum in $\HH$, and the bound of Theorem~\ref{main} at every $t\ge0$.
The greatest-element assertion in particular requires a nonzero
eigenvelocity in each fibre.

In \code{Statement.lean} the circular components $u_x\pm\ii u_y$
have orders $n\pm1$. Weak first derivatives of the velocity test its
zero extension. Second velocity derivatives and pressure derivatives
use interior tests.
This gives precisely the domain in \eqref{mode}. In the pipe the
tests are periodic across the ends of a cell. Orthogonality to
$H^1$ gradients defines $\HH$, and testing against $\HH$ gives
the projected equation. The continuous solution satisfies
\[
 \left(\int_0^t u(s)\dd s,\ u(t)-u(0)\right)
       \in\operatorname{graph}(\LL_R).
\]
This is the integrated characterisation of the same semigroup orbit.
Analyticity of the semigroup is not a separate conclusion in Lean.

For modal nonemptiness the Stokes
inverse on a nonzero sector is Hilbert--Schmidt. Completeness of
the chains of the perturbed pencil supplies an eigenvector in place
of the counting argument. For decay the formal proof bounds the
resolvent on a half-plane and applies the Hilbert space stability
criterion to a shifted direct sum over pipes. This gives the common
constant without a separate choice for each period.

\subsection*{Analytic hypotheses}
We give the argument names in \code{Main.lean}. For real equations
apply the results to real and imaginary parts componentwise.
A regular defining function gives boundary charts by the implicit
function theorem. Compact boundary admits a finite cover, hence
only finitely many components on a bounded open set. For density
and zero extension on unbounded sets, first cut off at infinity,
then localise in finitely many charts. First derivatives of the zero extension impose zero trace
on the function alone.
\par\smallskip\noindent\code{maurin} On a bounded domain with the cone property in dimension below four, a bounded linear map from a Hilbert space into $H^2$ is Hilbert--Schmidt into $L^2$. The balls and joining segments give a uniform cone. The finitely many weak derivative bounds give a bounded lift into $H^2$. Composition with the embedding gives compactness and square summability on every orthonormal sequence. One may restrict to the separable closed span of the adjoint range since the map vanishes on its orthogonal complement. {\small Adams and Fournier, Sobolev Spaces, 2nd ed., Thm. 6.61, and Reed and Simon, Methods of Modern Mathematical Physics I, VI.22(a,e).}
\par\smallskip\noindent\code{keldysh} Completeness of the chains of $I-T-zH$ on a separable Hilbert space for compact $T$ and compact injective self-adjoint $H$ of finite order. The singular values of $H$ are the eigenvalue moduli with multiplicity. A summable positive power can be rounded up to an integer since only finitely many values exceed one. {\small Gohberg and Kre\u\i n, Introduction to the Theory of Linear Nonselfadjoint Operators in Hilbert Space, Russian ed., 1965, V \S\,8, Thm. 8.2.}
\par\smallskip\noindent\code{hcount} A compact operator on a complex Banach space has countable spectrum. Use annuli bounded away from zero, then add zero. {\small Rudin, Functional Analysis, 2nd ed., Thm. 4.25(c).}
\par\smallskip\noindent\code{rellich} Compactness in $L^2$ of bounded $H^1$ sets on bounded regular domains. Take the closure of the bounded image in $L^2$. {\small Brezis, Functional Analysis, Sobolev Spaces and Partial Differential Equations, Thm. 9.16.}
\par\smallskip\noindent\code{density} Approximation in $H^1$ on a $C^1$ open set by restrictions of smooth functions of compact support. {\small Brezis, Cor. 9.8.}
\par\smallskip\noindent\code{brezis} The zero extension characterises $H^1_0$ on $C^1$ open sets. {\small Brezis, Prop. 9.18.}
\par\smallskip\noindent\code{hs} Unique Dirichlet Stokes solution with $H^2$ velocity and mean-zero $H^1$ pressure for $L^2$ forcing and mean-zero $H^1$ divergence on a bounded connected $C^{1,1}$ domain. Combine weak solvability and regularity, normalise pressure by connectedness and negate the usual forcing for $\lap u-\grad p=f$. {\small Boyer and Fabrie, Mathematical Tools for the Study of the Incompressible Navier--Stokes Equations and Related Models, IV.5.2 and IV.5.8.}
\par\smallskip\noindent\code{hp} Unique $H^2$ solution of the Dirichlet Poisson problem for $L^2$ data on the same domains. Use $\lap u=-f$ and the zero trace criterion. {\small Gilbarg and Trudinger, Elliptic Partial Differential Equations of Second Order, Thm. 9.15.}
\par\smallskip\noindent\code{evans} Global higher regularity for the uniformly elliptic Dirichlet problem in divergence form. The skew part of the principal array contracts to zero against second derivatives. Move its coefficient derivatives times first derivatives to the right. Given $H^{j+1}$ regularity they lie in $H^j$ for $0\le j\le m$ by the $C^{m+1}$ coefficient bounds. Apply the symmetric result successively to reach $H^{m+2}$. {\small Evans, Partial Differential Equations, 2nd ed., \S\,6.3.2, Thm. 5.}
\par\smallskip\noindent\code{temam} Higher regularity of velocity and pressure for stationary Stokes with prescribed divergence and boundary data. For $d\ge2$, $m\ge1$, $1<q<\infty$ and positive viscosity subtract the $W^{m+2,q}$ lift. Forcing of order $m$ and divergence of order $m+1$ give velocity and pressure of orders $m+2,m+1$. The given weak solution ensures compatibility on each component. Pressure constants do not affect regularity. {\small Temam, Navier--Stokes Equations, 1977, I \S\,2.5, Prop. 2.2.}
\par\smallskip\noindent\code{stein} Simultaneous extension for all integer Sobolev orders on a bounded $C^1$ domain. One extension works for every order including zero and every $1\le q\le\infty$. {\small Stein, Singular Integrals and Differentiability Properties of Functions, VI \S\,3, Thm. 5.}
\par\smallskip\noindent\code{sobolev} Whole-space Sobolev embedding into continuously differentiable functions of order $j$ when the excess order times the integrability exponent exceeds the dimension. Only a $C^j$ representative is required, with finite exponent $q\ge1$. {\small Adams and Fournier, Thm. 4.12 I A.}
\par\smallskip\noindent\code{whitney} A smooth even real function is a smooth function of the square. The even Taylor expansion gives smoothness at zero in the squared variable. Extend the resulting half-line function smoothly to $\R$. {\small Golubitsky and Guillemin, Stable Mappings and Their Singularities, IV \S\,3, Example A.}
\par\smallskip\noindent\code{hCC} A residue eigenvector without positive-integer resonance gives an analytic Frobenius factor. The divisors $(\mu+k)I-B(\tau)$ are invertible for $k\ge1$. On either real side $|t-\tau|^\mu$ has logarithmic derivative $\mu/(t-\tau)$. {\small Coddington and Carlson, Linear Ordinary Differential Equations, Thm. 6.1.}
\par\smallskip\noindent\code{hTeschl} An analytic inhomogeneous linear system has a unique solution for given initial data on a simply connected complex domain. Adjoin a constant coordinate and continue along paths by local uniqueness. {\small Teschl, Ordinary Differential Equations and Dynamical Systems, Thm. 4.7.}
\par\smallskip\noindent\code{sohr} Helmholtz decomposition with locally square-integrable potentials and the nonnegative self-adjoint Dirichlet Stokes operator with $H^2$ domain inclusion on uniform $C^2$ domains. The proper connected domain may be unbounded. The operator acts by projected $-\lap$ in the solenoidal space and its domain lies in the $H^1$ closure of solenoidal tests. {\small Sohr, The Navier--Stokes Equations, II.2.5.1 and III.2.1.1(a,d).}
\par\smallskip\noindent\code{taylorI} Support characterisation of $H^1_0$ on smooth compact domains, in periodic coordinates. Localise on the quotient in finitely many charts, including charts across the cell seam. {\small Taylor, Partial Differential Equations I, 2nd ed., Ch. 4 \S\,5 (5.1).}
\par\smallskip\noindent\code{taylorIII} On such flat quotients the nonnegative self-adjoint Stokes operator acts by the projected negative Laplacian on a domain contained in $H^2$ and in the $H^1$ closure of solenoidal tests. Use no slip and solenoidal density on the quotient. The flat metric removes the curvature terms. {\small Taylor, Partial Differential Equations III, 2nd ed., Ch. 17 \S\,5, Lemma 5.1, Prop. 5.2 and (5.14).}
\par\smallskip\noindent\code{hRange} For a dissipative operator, surjectivity at one positive shift gives the whole positive resolvent ray. The inverse bound $1/r$ propagates surjectivity by the Neumann series without assuming density. {\small Engel and Nagel, One-Parameter Semigroups for Linear Evolution Equations, II.3.14(ii).}
\par\smallskip\noindent\code{hGen} Generation with $\norm{T(t)}\le e^{ct}$ is equivalent to the real or complex resolvent criterion for a closed densely defined operator. Shift by $c$ for the contraction criterion. The derivative at zero is from the right and the resolvent bounds are $1/(r-c)$ and $1/(\re z-c)$. {\small Engel and Nagel, II.3.6.}
\par\smallskip\noindent\code{hOrbit} Continuous integrated solutions are precisely semigroup orbits. At zero the graph is single-valued, so the initial value is forced. {\small Engel and Nagel, II.6.3--4.}
\par\smallskip\noindent\code{hGP} Exponential stability on a Hilbert space is equivalent to a uniformly bounded resolvent on the open right half-plane. Onto shifts and a common lower norm bound give the inverse bound. No prior bound on the semigroup is required. {\small Engel and Nagel, V.1.11.}

\subsection*{Consequences of the finite tests}
Paths below start in \code{certificates/}. The hypotheses give the
following consequences of the tests, with their parameter ranges as
in the indicated computations.
\par\smallskip\noindent\code{hcheck} (2.1, \S\,9) For orders 1 to 10 on the two prescribed intervals, each column has four summable series and the wall determinant is nonzero. \code{energy/}.
\par\smallskip\noindent\code{hsign} (3.1, \S\,10) The three product inequalities hold on both terminal faces for each sign, with positive interval length. \code{notes/n0-real/}, \code{notes/replay/}.
\par\smallskip\noindent\code{hboxes} (6.1--6.2, \S\,11) The same 37,554 boxes cover the admissible triples and separate the two trace spaces at the comparison point. \code{notes/wall-scalar/}, \code{notes/compact-plane/}.
\par\smallskip\noindent\code{hstart} (7.1, \S\,11) The first form is positive on nonzero regular traces at the physical points of the 27 entry faces. \code{notes/contour/}, \code{notes/replay/}.
\par\smallskip\noindent\code{hderiv} (7.2, \S\,12) The Hermitian tests on states and derivatives satisfying the six equations are positive on each active side for nonzero states. \code{notes/contour/}, \code{notes/replay/}.
\par\smallskip\noindent\code{hwall} (7.3, \S\,13) The second form is negative on nonzero wall traces at the cap or ray match. \code{notes/contour/}, \code{notes/replay/}.

In \eqref{nr} the formal proof uses the lower bound $5.78$ for
$j_0^2$. For the energy test, moments force the determinant to
vanish at an eigenvalue. The tail majorant in Section~\ref{energyproof}
gives summability independently of the determinant test.
At the common edge in Computation~\ref{zero} the cap bound $3/5$
suffices. For $n\ge1$ the radial class in the compact test gives
Dirichlet fields on the disc. Vanishing to order $n$ makes the
angular and radial energy integrable at zero, and the wall value
vanishes. The first Bessel mode belongs to this class, so its
Rayleigh infimum is $j_n^2$. Separation holds throughout the same
closed boxes, including $l=0$ where present. The scaled entry faces
require no lower bound on $\kappa$. In the separating form
Lean uses $T/h$ as the second slow coordinate, absorbing
$1/D_s$ into the off-diagonal and $1/D_s^2$ into the last diagonal.
It differentiates the form and applies the matrix signs only on
sides traversed for positive length.

\newpage
\subsection*{Proof index}
We omit the namespace \code{Pipeflow} and the extension \code{.lean}.
Files are in \code{lean/Pipeflow/}. Numbers refer to sections or numbered
results. The last six names are hypotheses of the final theorem.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Name & File \\\midrule
1.1 Statement & \code{LinearStability} & \code{Statement} \\
1.1 Conditional theorem & \code{linearStability} & \code{Main} \\
2 Modal nonemptiness & \code{sectorExistence} & \code{SectorStokes} \\
2 Closedness and persistence & \code{modalGraphsAll} & \code{ModalGraph} \\
2 Regular radial fields & \code{regularCartesian} & \code{RegularCartesian} \\
2 Numerical range & \code{radialRange} & \code{RadialEnergy} \\
2 Zero axial frequency & \code{radialZero} & \code{RadialEnergy} \\
2 Energy margin & \code{energyMargin} & \code{EnergyMargin} \\
2 First crossing & \code{firstNeutral} & \code{Crossing} \\
3 Interior estimate & \code{zeroInterior} & \code{ZeroInterior} \\
3 Last interval & \code{terminalBound} & \code{ZeroTerminal} \\
3 Axisymmetric exclusion & \code{axisExclusion} & \code{AxisExclusion} \\
3 Integral sign argument & \code{zeroLastTest} & \code{ZeroTest} \\
4 Neutral wave equations & \code{reduceWave} & \code{WaveReduction} \\
4 Integral inequalities & \code{wavePairings} & \code{WavePairings} \\
4 Frequency bound & \code{frequencyWidth} & \code{FrequencyWidth} \\
4 Speed bound & \code{speedBound} & \code{SpeedBound} \\
5 Regular germ & \code{sixGerm} & \code{SixGerm} \\
5 Analytic continuation & \code{globalSix} & \code{GlobalSix} \\
6 Trivial intersection test & \code{compactMatch} & \code{CompactMatch} \\
6 Regular and wall traces & \code{matchTrace} & \code{CompactMatch} \\
7 Agreement at the join & \code{Contour.agreement} & \code{ContourSepJoin} \\
7 Choice of match & \code{Contour.matching} & \code{ContourSepThreshold} \\
7 Separation & \code{contourSeparation} & \code{ContourSeparation} \\
7 Exclusion of neutral waves & \code{excludeNeutral} & \code{Neutral} \\
7 Derivative tests & \code{Contour.positiveRates} & \code{ContourRateTest} \\
7 Strict modal negativity & \code{negativeOfNoNeutral} & \code{SpectralReduction} \\
8 Small axial frequency & \code{radialSmall} & \code{RadialEnergy} \\
8 Maxima and spectral gap & \code{uniformSpectralEdge} & \code{SpectralReduction} \\
8 Half-plane bound & \code{halfPlaneModes} & \code{DecayJoinModes} \\
8 Stokes problem & \code{pipeStokes} & \code{PipeStokes} \\
8 Fourier decomposition & \code{fourierPipe} & \code{FourierPipe} \\
8 Common decay estimate & \code{decayUniform} & \code{DecayUniform} \\
8 Uniformity in frequency & \code{uniformResolvent} & \code{UniformResolvent} \\
9 Necessary determinant & \code{EnergyMargin.determinant} & \code{EnergyMarginDet} \\
2.1 Wall determinant & \code{hcheck} & \code{Main} \\
3.1 Product signs & \code{hsign} & \code{Main} \\
6.1, 6.2 Cover and traces & \code{hboxes} & \code{Main} \\
7.1 Entry sign & \code{hstart} & \code{Main} \\
7.2 Matrix signs & \code{hderiv} & \code{Main} \\
7.3 Wall sign & \code{hwall} & \code{Main} \\
\bottomrule
\end{tabular}
\end{center}

\end{document}